\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.02in,top=0.97in,bottom=1in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,unicode,hypertexnames=false]{hyperref}
\hypersetup{
 pdftitle={Sharp Weyl Derivative Bounds and Realizing Metrics for All High-Order Constant Q-Curvature Equations},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Conformal geometry and critical elliptic equations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\code}[1]{\texttt{#1}}
\title{Sharp Weyl Derivative Bounds and Realizing Metrics for All High-Order Constant $Q$-Curvature Equations}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
For the constant positive \(Q_{2N}\)-curvature equation, \(N\ge3\),
we determine two orders of Weyl vanishing in the known range of
noncompactness on the sphere. We work on smooth closed manifolds
with invertible GJMS operator and strictly positive Green function
off the diagonal. Set \(\mu=(\max u)^{-2/(n-2N)}\).
Wherever \(u\ge\kappa\max u\), for fixed \(0<\kappa<1\), the sharp
bounds are \(\lvert\nabla^bW\rvert=O(\mu^{\ell-b})\),
\(0\le b\le\ell\), with \(\ell\in\{2,4,6\}\).
At a limit of maxima the first possible nonzero derivative has
order \(\ell\) or \(\ell+1\). In the latter case every bound is
little-oh, with no universal modulus for smooth metrics.
The distinction comes from a translation symmetry forced on the
leading Weyl polynomial by accumulation on a fixed metric.
We construct metrics realizing the sharp rates and characterize
their closure, including the obstruction at the critical jet.
\end{abstract}

\section{\texorpdfstring{T\kern0.04em wo}{Two} orders of Weyl vanishing}\label{sec:1}

Consider the sixth-order equation in dimension \(52\). At global
maxima \(x_i\) of heights \(m_i\to\infty\) put \(\mu_i=m_i^{-1/23}\).
On any fixed smooth metric satisfying the hypotheses below,
\(\lvert W(x_i)\rvert/\mu_i^2\to0\). How slowly can this quotient
decay? On one smooth sphere we obtain
\[
 \frac{\lvert W(x_i)\rvert}{\mu_i^2}\asymp e^{-i},
 \qquad \mu_i\asymp e^{-i^2}.
\]
Thus the quotient tends to zero more slowly than every positive
power of \(\mu_i\). Even \(\nabla^2W(x_i)\) must tend to zero,
whereas \(\nabla^3W\) can be nonzero at the limit of the maxima.

Let \(P_g=P_{2N,g}\) be the Graham--Jenne--Mason--Sparling (GJMS)
operator with principal part \((-\Delta_g)^N\). Throughout, \((M^n,g)\)
is smooth and closed, \(P_g\) is invertible and its Green kernel is
strictly positive off the diagonal. Set
\[
 h=n-2N,\qquad a=h/2,\qquad v=n/2,\qquad p=(n+2N)/h .
\]
For a fixed \(c>0\) consider all smooth positive solutions of
\[
 P_g u=c u^p,\qquad m=\max_M u,\qquad \mu=m^{-1/a}.
\]
The metric \(u^{2/a}g\) has \(Q_{2N}\)-curvature \(c/a\).
For the Weyl tensor \(W=W_g\), let \(Z_j(g)\) be the common zero set
of \(W,\nabla W,\ldots,\nabla^j W\).

Why can the two orders differ? The dilation identity first detects
a metric degree \(D\) at which the quadratic form can be negative.
Curvature differentiates the metric twice, giving the power
\(\ell=D-2\). For the derivative of order \(\ell\) to survive,
the Taylor expansions at successive maxima must also be compatible
with a single nonzero jet at their limit. As we shall see, this
forces the leading Weyl polynomial to be constant along lines in
one direction. Imposing that symmetry can reverse the sign.

\subsection{The classification}
We consider integers \(N\ge3\) and \(h\ge h_0(N)\) with the following lower bounds.
\[
\begin{array}{c|ccccc}
 N&3&4,5&6\text{--}8&9\text{--}17&\ge18\\ \hline
 h_0(N)&21&20&19&18&17
\end{array}
\]
We make no assertion below this range. The tables encode the
first failing degree and the outcome of the second test in a
signed integer \(\sigma\). A positive \(\sigma\) means that the
minimum for a nonzero transverse Weyl example is still negative
after the symmetry is imposed. For negative \(\sigma\) the
restricted form is positive definite. Set
\[
 D=|\sigma|,\qquad \ell=D-2,\qquad
 L=\begin{cases}\ell & \sigma>0,\\ \ell+1 & \sigma<0.\end{cases}
\]
For \(17\le h\le24\), each entry \((N_0,\sigma)\) gives the value
starting at \(N=N_0\) and continuing up to the next change.
\begin{center}
\begin{tabular}{@{}cl@{\qquad\qquad}cl@{}}
\toprule
\(h\)& Changes in \(\sigma\) & \(h\) & Changes in \(\sigma\)\\
\midrule
17 & \((18,-8), (19,8), (42,-6), (59,6)\) & 21 & \((3,8), (7,6)\)\\
18 & \((9,8), (18,-6), (20,6)\) & 22 & \((3,8), (5,-6), (6,6)\)\\
19 & \((6,8), (11,-6), (12,6)\) & 23 & \((3,8), (4,-6), (5,6)\)\\
20 & \((4,8), (9,6)\) & 24 & \((3,8), (4,6)\)\\
\bottomrule
\end{tabular}
\end{center}
For \(25\le h\le46\) take \(\sigma=6\) if \(N<A\),
\(\sigma=-4\) if \(A\le N<B\), and \(\sigma=4\) if \(N\ge B\).
Thus \(A=B\) gives an empty middle interval.
\begin{center}
\begin{tabular*}{0.93\textwidth}{@{\extracolsep{\fill}}c*{11}{r}@{}}
\toprule
\(h\)&25&26&27&28&29&30&31&32&33&34&35\\
\midrule
\(A\)&474&84&49&35&28&23&20&18&16&14&12\\
\(B\)&\(\infty\)&111&56&39&30&25&21&19&16&15&13\\
\midrule
\(h\)&36&37&38&39&40&41&42&43&44&45&46\\
\midrule
\(A\)&11&10&9&8&7&7&6&5&4&4&3\\
\(B\)&12&11&10&9&8&7&6&5&5&4&4\\
\bottomrule
\end{tabular*}
\end{center}
For every \(h\ge47\) take \(\sigma=4\). In particular \(D<a\)
throughout. The exceptional case \(L=\ell+1\) occurs for infinitely
many orders, for example on \(n=2N+25\) for every \(N\ge474\).

\begin{theorem}\label{thm:main}
For every pair in this range the following statements hold.
\begin{enumerate}
\item At every global maximum \(x\) one has
\begin{equation}\label{eq:1}
 |\nabla^b W(x)|_g\le C\mu^{\ell-b}\qquad (0\le b\le\ell).
\end{equation}
The constant may depend on \(g,N,c\). If \(\sigma<0\), the bounds
improve to \(o(\mu^{\ell-b})\) as \(m\to\infty\), including for
\(b=\ell\), uniformly over all choices of maximum on the
fixed metric. Both conclusions hold
uniformly on \(\{u\ge\kappa m\}\) for each fixed \(0<\kappa<1\),
with constants also allowed to depend on \(\kappa\).
\item For integers \(j\ge0\) the implication
\begin{equation}\label{eq:2}
 Z_j(g)=\varnothing\quad\Longrightarrow\quad
 \text{the positive solution set is compact in }C^\infty(M)
\end{equation}
holds throughout the class exactly for \(j<L\).
\item For each pair there is one smooth metric on \(\mathbb S^n\)
satisfying the hypotheses, with \(Z_L(g)=\varnothing\), and a
sequence of solutions with \(m_i\to\infty\). All their global maxima
converge to one point of exact Weyl vanishing order \(L\).
Simultaneously at every such maximum,
\begin{equation}\label{eq:3}
 |\nabla^b W|\asymp\eta_i\mu_i^{\ell-b}\quad(0\le b\le\ell),
 \qquad |\nabla^L W|\asymp 1 .
\end{equation}
Here \(\eta_i=1\) for \(\sigma>0\) and \(\eta_i=e^{-i}\) for
\(\sigma<0\). One may take \(\mu_i\asymp e^{-i^2}\). In the latter
case, given any positive \(\omega(t)\to0\) as \(t\downarrow0\),
one can choose smaller scales in the construction so that
\(\eta_i/\omega(\mu_i)\to\infty\).
\end{enumerate}
The realizing metric can itself be chosen to have constant positive
\(Q_{2N}\)-curvature.
\end{theorem}

Emptiness of \(Z_j\) becomes a weaker hypothesis as \(j\) increases.
The theorem determines the last sufficient index \(L-1\). For an
individual metric, a point in \(Z_{L-1}\) need not be a possible
limit of maxima. We give a further obstruction in
Section~\ref{sec:8}. No gain of a fixed positive power in \eqref{eq:1}
is possible, even for a single derivative. In the little-oh cases the
last quantifier in the theorem rules out a universal vanishing modulus
even with metric-dependent multiplicative constants.

\begin{corollary}[Order six]\label{cor:six}
For \(N=3\) the classification is
\[
\begin{array}{c|rrrr}
 n&D&\ell&L&L-1\\ \hline
 27\text{--}30&8&6&6&5\\
 31\text{--}51&6&4&4&3\\
 52&4&2&3&2\\
 \ge53&4&2&2&1
\end{array}
\]
In dimension \(52\), with \(\mu=m^{-1/23}\), every sequence of global
maxima with \(m\to\infty\) satisfies
\[
 |W|=o(\mu^2),\qquad |\nabla W|=o(\mu),\qquad |\nabla^2 W|=o(1).
\]
All three quotients can be comparable to \(e^{-i}\) on the same
sequence with \(\mu_i\asymp e^{-i^2}\), while the third derivative
has a nonzero limit in a smooth local frame.
\end{corollary}
\begin{proof}
Substitute \(h=n-6\) and \(N=3\) in the tables and apply
Theorem~\ref{thm:main}. The sign calculation at \(52\) is given in
Section~\ref{sec:witness}.
\end{proof}

The sharpness assertion also has a local form in the space of
metrics. Let \(\mathcal G\) be the smooth metrics on \(M\) satisfying
our two operator hypotheses. For \(o\in M\) and an integer \(s\ge L\),
let \(\mathcal R_s(o)\subset\mathcal G\) consist of metrics with
\(Z_s=\varnothing\) and exact Weyl vanishing order \(s\) at \(o\)
admitting solutions with \(m_i\to\infty\) whose global maxima
all converge to \(o\) and satisfy \eqref{eq:3} with \(L\) replaced
by \(s\). Take \(\eta_i=1\) for \(s=\ell\) and \(\eta_i=e^{-i}\)
for \(s>\ell\). Set \(Z_{-1}=M\). Sequences may start at any
sufficiently large integer \(i_0\).

\begin{theorem}[Prescribed point and order]\label{thm:closure}
For every pair in the classification, every \(o\in M\), every
integer \(s\ge L\), every integer \(1\le r\le s+1\) and \(0<\alpha<1\),
\[
 \overline{\mathcal R_s(o)}^{\,C^{r,\alpha}}\cap\mathcal G
 =\{g\in\mathcal G:o\in Z_{r-2}(g)\}.
\]
The same identity holds for the \(C^r\) closure.
The approximating metrics may be chosen to agree with \(g\)
through order \(r\) at \(o\) and to have \(\nabla^s W\)
nowhere zero. One can take \(\mu_i\asymp e^{-i^2}\) or, for
\(s>\ell\), enforce the modulus assertion of
Theorem~\ref{thm:main} by taking smaller scales. The solutions
can have unique nondegenerate global maxima and satisfy
\[
 u_i^{p+1}dv_g\rightharpoonup V_c\,\delta_o,\qquad
 \int_M u_i^{p+1}\,dv_g<V_c ,
\]
where \(g\) denotes the realizing metric and \(V_c\) is the volume
of the round sphere scaled to \(Q_{2N}=c/a\).
\end{theorem}

In particular one may prescribe the point and order on every
\(M\) with \(\mathcal G\ne\varnothing\), even in an arbitrarily
small \(C^{1,\alpha}\) neighborhood of a given metric in \(\mathcal G\).
For \(1\le r\le L+1\), a metric in \(\mathcal G\) lies in the
\(C^{r,\alpha}\) closure of metrics in \(\mathcal G\) with noncompact
solution set exactly when \(Z_{r-2}(g)\ne\varnothing\). Necessity follows by
taking a convergent subsequence of limiting maxima and using
Theorem~\ref{thm:main}. Sufficiency follows by taking \(s=L\).

At regularity \(D=\ell+2\) one sees the entire order-\(\ell\)
Weyl jet. Suppose \(o\in Z_{\ell-1}(g)\). In an orthonormal frame
write
\[
 T_o(y)=\frac1{\ell!}\nabla^\ell W_g(o)[y,\ldots,y].
\]
Let \(A\) be the unique normal homogeneous metric coefficient
of degree \(D\) with linearized Weyl tensor \(T_o\)
(Section~\ref{sec:2}). For the dilation form of Section~\ref{sec:4}
put
\[
 \mathfrak d(A)=
 \min_{B\in\bigoplus_{j=2}^{D-1} J_j}\mathcal D(A+B).
\]
Proposition~\ref{prop:sign} gives positivity on the lower degrees,
so the minimum is a continuous quadratic form. Orthogonal
invariance makes it independent of the frame.

\begin{theorem}[Closure at the critical jet]\label{thm:critical}
For each pair in the classification let \(\mathcal N(o)\) consist
of the metrics in \(\mathcal G\) admitting a sequence of solutions
with \(m_i\to\infty\) and a choice of global maxima converging to \(o\). For the \(C^D\) topology and for every
\(C^{D,\alpha}\) topology with \(0<\alpha<1\), the closures of
\(\mathcal N(o)\) and \(\mathcal R_L(o)\) in \(\mathcal G\)
coincide. They consist precisely of the metrics satisfying
\begin{equation*}
 o\in Z_{\ell-1}(g),\qquad
 \partial_e T_o=0\ \text{for some unit }e,\qquad
 \mathfrak d(A)\le0 .\tag{J}\label{eq:jets}
\end{equation*}
For \(\sigma<0\) this reduces to \(o\in Z_\ell(g)\).
Under \eqref{eq:jets} the approximating metrics in \(\mathcal N(o)\)
can always agree with \(g\) through degree \(D\) at \(o\).
For \(\sigma>0\) such agreement in \(\mathcal R_L(o)\) is possible
exactly when \(\mathfrak d(A)<0\). Indeed, if \(\mathfrak d(A)=0\),
then along any sequence of global maxima tending to \(o\) with
\(m\to\infty\) on a fixed metric with this jet, \eqref{eq:1}
is little-oh for every odd \(b<\ell\).
\end{theorem}

Allowing \(o\) to vary gives the corresponding criterion for the
closure of all metrics with noncompact solution set. Indeed the
conditions in \eqref{eq:jets} are closed also for moving points,
and \(M\) is compact.

The absence of a modulus in Theorem~\ref{thm:main} depends on
the regularity class. Near a limiting point, slow decay would
produce accumulating simple zeros of a fixed system of \(n\)
components of \(\nabla^{\ell-1}W\).

\begin{corollary}[Real analytic metrics]\label{cor:analytic}
Suppose \(\sigma<0\) and \(g\) is real analytic. For each fixed
\(0<\kappa<1\), uniformly on \(\{u\ge\kappa m\}\),
\[
 |\nabla^b W|\le C\mu^{\ell+\nu-b}\quad (0\le b\le\ell),
 \qquad \nu=\min(1,a-D).
\]
Here \(\nu=1\) except for \((N,n)=(18,53)\), where \(\nu=1/2\).
It suffices that \(g\) be locally conformal to a real analytic
metric near each point of \(Z_\ell(g)\).
\end{corollary}

\subsection{Background and the two tests}
For the Yamabe equation, Khuri, Marques and Schoen
\cite[Theorems~1.2 and~6.1]{KMS} related Weyl vanishing to a
quadratic form on metric coefficients. Brendle and Marques
\cite{BM} constructed noncompact families on a fixed sphere in
dimensions \(25\) through \(51\). Gong, Li and Matos
\cite[Theorem~1.1]{GLM} prescribe the point and every allowed finite
order on any closed connected manifold of positive Yamabe type.
The least orders are \(6,4,2\) in dimensions \(25\)--\(29\),
\(30\)--\(51\) and \(n\ge52\), respectively. Their transverse
perturbations and use of two Weyl tensors motivate our construction.
In order four, Wu and Peng \cite[Theorem~1.1 and \S\S4--8]{WP}
obtain simultaneous rates at all global maxima on one sphere
by combining first departure from a bubble with a transverse
metric perturbation.

In arbitrary order \(2N\), Mazumdar and Premoselli
\cite[Theorem~1.1]{MP} prove compactness under the same operator
hypotheses when \(n\ge2N+4\) and \(W\) is nowhere zero. Our question,
in the smaller range of dimensions specified above, is how many
derivatives one may include in this nonvanishing criterion.
The regular part at the first comparison radius in
\cite[Proposition~4.4]{MP} is controlled under a local growth
assumption. At peaks comparable in height to the global maximum,
the height bound itself will give the sign we need, even in the
presence of another peak near the comparison sphere.

Gong, Kim and Wei constructed sixth-order examples for \(n\ge27\)
\cite[Theorem~1.4]{GKWlow}. They observed that a linear polynomial
in the squared radius suffices from dimension \(52\)
\cite[Remark~1.5(7)]{GKWlow}. Their general construction
\cite[Theorem~1]{GKWnon} gives precisely the range \(h\ge h_0(N)\)
for \(N\ge3\). Their formula for the Hessian at an Einstein metric
\cite[Theorem~2]{GKWnon} and their analysis of the Pohozaev form
\cite[Theorem~1.2 and Corollary~4.7]{GKWamb} locate, for each
order, the first dimension where positivity below degree \(a\)
fails. Their compactness theorem in the complementary range
also assumes a positive mass condition.

Fix now both the order and the dimension. We seek the \emph{first
degree} at which positivity fails. The spherical projection and
angular reduction follow the approach of Gong, Kim and Wei
\cite[\S3, Lemma~4.3 and Propositions~4.4 and~4.6]{GKWamb}.
Transferring the angular derivatives first lets us use their
telescoping method \cite[Lemma~6.4 and Theorem~6.5]{GKWnon}
in a triangular recurrence starting from one beta integral.
We give the reductions and estimates here.

A second question arises only when the centers approach one point
on a fixed metric. Suppose \(x_i\to x_*\) and the order-\(\ell\)
jet survives. If \(d_g(x_i,x_*)=O(\mu_i)\), the limiting Weyl
polynomial at the bubble scale is a translate of a homogeneous
polynomial. The translation identities remove this shift from
the dilation identity. The dilation form would then be strictly
positive, whereas the exterior flux forces it to be nonpositive.
Thus the distance must be large compared
with \(\mu_i\). Taylor expansion in the direction of approach then
forces the leading Weyl polynomial to be invariant under translations
along that direction. We must minimize again with this restriction
on the top coefficient alone.

Sections~\ref{sec:2}--\ref{sec:4} reduce the unrestricted problem
to matrices. The first \(j\in\{1,2,3\}\) with \(P_{2,0,j}<0\)
in \eqref{eq:14} gives \(D=2+2j\). Sections~\ref{sec:5}
and~\ref{sec:6} show that the sign of \(-S_D\) in \eqref{eq:16}
determines the outcome under the axial restriction.
Sections~\ref{sec:7} and~\ref{sec:8} derive the two flux identities
and the bounds. In Section~\ref{sec:9} we prescribe the centers,
scales and leading jet, varying quadratic metric terms to solve the
dilation and translation equations. The scalar correction for a
general leading jet recovers the very same form as in the upper
bound. A local Green function estimate permits the construction
on a general manifold, and compactness of a product of parameter
boxes gives one metric for the entire sequence.

\section{Geometric preliminaries and normal metric jets}\label{sec:2}

\subsection{Normalization and the linearized equation}
Let \(g_c=\Omega^2\delta\) be the unit round metric in stereographic
coordinates, where \(\Omega=2/(1+|x|^2)\), and set \(U=\Omega^a\).
The ambient construction \cite{GJMS,FG} gives conformally
covariant operators. Formal self-adjointness follows from the
scattering construction \cite[corollary to Theorem~1]{GZ} and
is also visible in Juhl's formulae \cite[Theorems~1.1 and~1.2]{FGJ}.
With our choice of principal part, covariance and Gover's Einstein
factorization \cite[Theorem~1.2]{Gover} give
\[
 P_{f^{2/a}g}w=f^{-p}P_g(fw),\qquad
 P_{g_c}=\prod_{j=1}^N(-\Delta_{g_c}+(v-j)(v+j-1)).
\]
The condition \(N<n/2\) keeps the necessary normal-form coefficients
below the obstruction in even dimension. For \(\widehat g=f^{2/a}g\)
with \(f>0\), covariance gives
\(G_{\widehat g}(x,z)=G_g(x,z)/(f(x)f(z))\), preserving invertibility
and positivity of the kernel.

By multiplying each solution by the same positive constant we can
and do take \(c=P_{g_c}1=\prod_{j=1}^N(v-j)(v+j-1)\). Then
\((-\Delta)^NU=cU^p\). We use \(\lambda=2m^{-1/a}=2\mu\)
in the blow-up coordinates, so the rescaled height is \(U(0)=2^a\).
Constant rescalings leave all the assertions unchanged.

The inverse kernel in smooth bounded families with uniformly bounded inverse has leading
singularity \(c_*d_g^{-2a}\), where \(c_*>0\) is the Euclidean fundamental solution
coefficient. The remainder is \(O(d_g^{1-2a})\) and the derivative of order \(j\) of the
kernel is \(O(d_g^{-2a-j})\) locally off the diagonal. These follow by freezing the
principal symbol in the order \(-2N\) parametrix, the subsequent symbol starting at
order \(-2N-1\). Smooth families here need only finitely many seminorms for any fixed
estimate. In particular positivity of the inverse kernel is open in
the smooth topology at every metric in \(\mathcal G\), using the
leading term near the diagonal and continuity on its compact
complement. On the sphere positivity follows by stereographic covariance.

Set \(E=\dot H^N(\mathbb R^n)\) with squared norm \(\int w(-\Delta)^Nw\). The map
\(w=U\bar w\) identifies it with the spherical energy space by covariance and density (a
point has zero \(H^N\) capacity). By the round eigenvalues the operator
\[
 \mathcal L=(-\Delta)^N-pcU^{p-1}
\]
has kernel \(K\) spanned by \(ZU=(x\cdot\partial+a)U\) and \(\partial_j U\). On scalar harmonics of degree
\(l\), the eigenvalue of \(P_{g_c}\) is
\(\Gamma(v+l+N)/\Gamma(v+l-N)\). For the linearization subtract \(pc\). Thus the ratio of the spherical eigenvalue at degree
one to that at zero is \(p\), and the eigenvalues are strictly increasing. On the energy
orthogonal complement the inverse to the dual complement is bounded, including on the
constant spherical mode.

\subsection{Normal representatives}

The local bounds will be estimates on Taylor coefficients of the metric.
We first identify exactly which part of each coefficient is detected by
curvature. For \(d\ge2\) let
\[
 J_d=\{H(x)=H(x)^t:\ H\text{ is a homogeneous polynomial of degree }d,\
 H(x)x=0,\ \tr H=0\}.
\]

\begin{lemma}[Normal representatives]\label{lem:normal} Every homogeneous metric
coefficient of degree \(d\ge2\) has a unique representative in \(J_d\) modulo \(\partial_i V_j+\partial_j
V_i+f\delta_{ij}\), with \(V,f\) homogeneous of degrees \(d+1,d\). The kernel of the
linearized Euclidean Weyl
operator \(W'\) consists precisely of such gauge terms. In particular
\(W'\) is injective on \(J_d\).
\end{lemma}
\begin{proof}
First take the trace-free part. Contraction by \(x\) of the trace-free Lie derivative is
a square linear map on degree \(d+1\) vector polynomials. For an element in its kernel
put \(b=\operatorname{div}V\). Euler's identity gives
\[
 d V=-\partial(x\cdot V)+2xb/n,\quad x\cdot V=|x|^2 b/[n(d+1)],
 \quad |x|^2\Delta b=-(n-2)d(d-1)b.
\]
Harmonic decomposition gives nonnegative eigenvalues for the operator on the left,
proving invertibility.

The linearized flat Weyl tensor \(W'\) has exactly this gauge kernel. Indeed zero linear
Weyl implies by the contracted Bianchi identity that the linear Schouten tensor is
Codazzi, hence a Hessian by two polynomial integrations. Remove it by a conformal
change. Zero linear Riemann then makes the linear Christoffel symbols Hessians of a
vector field by the same integration, and the remaining constant metric term vanishes by
homogeneity. Degrees zero and one are entirely gauge.
\end{proof}

At any center first take geodesic coordinates, then use these transformations
successively on the logarithm of the metric through any fixed degree \(T\). They
preserve earlier degrees, the orthonormal frame and the value one and zero differential
of the conformal multiplier. Cutoffs on a uniform neighborhood extend the conformal
changes globally. The resulting charts and factors have uniform smooth bounds by
compactness and the finite construction. Thus in these coordinates
\begin{equation}\label{eq:4}
 g=\exp(\textstyle\sum_{d=2}^T H_d+O(|x|^{T+1})),\qquad H_d\in J_d .
\end{equation}
The remainder obeys differentiated Taylor estimates. For each
\(2\le d\le T\), the order-\((d-2)\) Weyl derivative at the center
is \(\partial^{d-2} W'[H_d]\) plus products of lower coefficients
of total degree \(d\), by rescaling. Changing back the conformal multiplier adds bounded
linear combinations of lower Weyl derivatives, since the Weyl tensor is conformally
covariant.

In particular vanishing of the lower coefficients is equivalent to vanishing of the
corresponding Weyl jets. The construction also works smoothly in the center within each
frame chart.

\section{The metric Hessian after the scalar correction}\label{sec:3}

A change of coordinates or of conformal representative moves
both the metric and the bubble. A second variation with the
bubble held fixed can therefore detect a pure gauge term.
To obtain a form on the quotient of Section~\ref{sec:2}, we let
the scalar variable vary to first order with the metric. Consider
\[
 J(g,w)=\tfrac12\int wP_g w\,dv_g-\tfrac c{p+1}\int(w_+)^{p+1}\,dv_g .
\]
Here \(w_+=\max(w,0)\). The scalar variation at \((g_c,1)\)
vanishes by the equation. Its metric variation is represented by a
constant multiple of \(g_c\) by rotation invariance. Joint conformal
invariance of \(J\), tested on a constant rescaling, forces that
multiple to be zero. Covariance transfers this criticality to
\((\delta,U)\) for compactly supported metric variations.

The mixed scalar source \(F_H=DP_\delta[H]U\) for a trace-free variation annihilates
\(K\) by differentiating this criticality along bubbles. Write \(w_H\) for any energy
solution of \(\mathcal L w_H=-F_H\). The corrected bilinear form is
\begin{equation}\label{eq:5}
 J_{gg}(H,G)+J_{gw}(G,w_H).
\end{equation}
Here and below the flat Hessians are at the centered bubble, in exponential metric
coordinates. In fact \(J_{gw}(G,w_H)=\langle F_G,w_H\rangle
=-\langle\mathcal L w_G,w_H\rangle\), which proves symmetry and
independence of the kernel ambiguity. The form annihilates coordinate and conformal changes by differentiating invariance of \(J\) at a
critical point, with the accompanying change in the scalar variable.

On the sphere the York decomposition splits a trace-free tensor
orthogonally into a transverse traceless (TT) tensor and a
trace-free Lie derivative. Write \(\Pi\) for projection onto the
first summand. The normal equation for the second is elliptic
modulo conformal Killing fields, so \(\Pi\) is bounded on \(H^N\).
This projection removes precisely the part whose scalar variation
is prescribed by invariance.
\begin{proposition}[Corrected Hessian]\label{prop:hess}
The mixed source on the sphere vanishes for TT variations. For
trace-free metric polynomials of degrees less than \(a\), the expression
in~\eqref{eq:5} is
\begin{equation}\label{eq:6}
 \begin{gathered}
 -\frac a2 C_{N,n}\,\mathcal B(H,G),\qquad \mathcal A=\nabla^*\nabla+2,\\
 \mathcal B(H,G)=\langle\Pi(\Omega^2 H), b_N(\mathcal A)\Pi(\Omega^2 G)\rangle_{g_c},
\end{gathered}
\end{equation}
where \(C_{N,n}>0\), \(b_N\) has degree \(N\) and is strictly positive on positive
arguments. The pairing
\(\mathcal B\) descends to the polynomial quotient and is positive
definite on \(\bigoplus_{2\le d<a} J_d\).
\end{proposition}

\begin{proof}[Reduction to smooth TT variations]
We first explain why the smooth calculation below suffices. The
gauge component of a metric variation, together with its scalar
component under the same transformation, lies in the kernel of the
joint Hessian by invariance at a critical pair. On the TT component
the scalar correction can be taken to be zero as soon as the mixed
source vanishes. The metric Hessian on the TT component therefore gives
the entire corrected form. Formula \eqref{eq:6} holds by continuity for polynomial
tensors of degree \(<a\). At the omitted pole a degree \(d\) term and its \(j\)-th
derivatives are \(O(r^{-d-j})\) in pole distance. Cutting off there converges in
\(H^N\). The mixed and second variations are bounded in these norms by integration by
parts, as detailed also in Section~\ref{sec:7}.

A polynomial in the nullspace of \(\mathcal B\) is gauge by interior elliptic regularity
and conformal covariance of the trace-free Lie derivative. Conversely a trace-free
polynomial gauge of degree \(d<a\) has zero projection. Its vector generator of degree
\(d+1\) in flat coordinates has round norm \(O(r^{1-d})\) at the omitted pole and
derivatives of order \(j\) of size \(O(r^{1-d-j})\). Cutting off gives convergence in
\(H^{N+1}\) and its trace-free Lie derivative converges in \(H^N\). This justifies
passing to the polynomial quotient even for generators growing at infinity. Thus
\(\mathcal B\) is positive definite on the sum of the \(J_d\).
\end{proof}

\subsection{Ambient calculation of the Hessian}

\begin{proof}[Proof of Proposition~\ref{prop:hess} for smooth TT variations]
We compute the sign and the common factor, retaining both until the
matrix calculation. Put \(A_0=1+\rho/2,\ \nu=N-v\). Use the ambient metric
\(2\rho\,dt^2+2t\,dt\,d\rho+t^2g_\rho\) and the normal
form Ricci equations \cite[Chapter~3, (3.17)]{FG}. For a unit
TT eigentensor of \(\mathcal A\) with eigenvalue \(x\), take the exponential path at the
boundary. Its ambient first variation is \(A_0^2\psi H\). Indeed the tangential Ricci
equation is
\[
 \rho g''-\rho g'g^{-1}g'+\tfrac\rho2\operatorname{tr}(g^{-1}g')g'
 -(v-1)g'-\tfrac12\operatorname{tr}(g^{-1}g')g+\Ric(g)=0
\]
with \(g=g_\rho\). Substitution at \(A_0^2g_c\), using \(2\mathrm{Ric}'(H)=(\mathcal
A+2(n-1))H\) on TT tensors, gives
\[
 2\rho A_0^2\psi''+(n\rho A_0-(n-2)A_0^2)\psi'+x\psi=0,\qquad \psi(0)=1 .
\]
The trace and divergence constraints have zero first variation. Uniqueness of normal
form coefficients suffices through the required orders. For \(\Theta\) the integral
against the original volume of the second variation of \(\log\det g_\rho\), the normal
equation \((\log\det g_\rho)''=-\operatorname{tr}((g^{-1}g')^2)/2\) gives
\begin{equation}\label{eq:7}
 (A_0^2\Theta')'=-A_0^2(\psi')^2,\qquad
 \Theta'(0)=-x/[2(n-1)] .
\end{equation}
For the initial value use \(\operatorname{tr}(g_0^{-1}g'_0)=R/(n-1)\) and differentiate
the total scalar curvature along the pointwise volume-preserving path. Its second
derivative is \(-\langle H,\mathrm{Ric}'H-(n-1)H\rangle\). Polarization gives the
corresponding inner product in~\eqref{eq:7}, so distinct eigenspaces decouple.

For clarity the homogeneous harmonic extension \(t^\nu f\) of 1 has equation, through
degree \(N-2\),
\[
 -2\rho f''+(2N-2-2\rho V'/V)f'+\Delta_{g_\rho}f+\nu(V'/V)f=0,
 \qquad V=\sqrt{\det g_\rho/\det g_0}.
\]
The coefficient of degree \(N-1\) of the left side times \(2^{N-1}((N-1)!)^2/\nu\) is
\(Q_{2N}=P_g1/a\). This follows by applying the remaining ambient Laplacians to the
first nonvanishing term, with multipliers \(-2j(N-j)\), \(1\le j<N\), and including the
sign of \((-\widetilde\Delta)^N\). At the sphere the spatially constant solution is
\[
 f={}_2F_1(v-N,v;1-N;-\rho/2)\pmod{\rho^N}
\]
by coefficient comparison. Since \(V\) has zero first variation and every spatial
Laplacian kills constants, the first variation of \(f\) and of the obstruction vanishes.
This proves the assertion about the mixed source.

On twice differentiating, the integrated unknown second variation of \(f\) drops out
after multiplication by \(A_0^n f\) and extraction of degree \(N-1\). Indeed the radial
operator is formally symmetric for the residue with weight \(\rho^{-N}A_0^n\), by
divergence form, and the unknown has zero constant term. Explicitly, if \(\mathcal R\)
is the round radial operator and
\(w\) denotes the integrated second variation of the extension,
\[
 \rho^{-N}A_0^n(f\mathcal Rw-w\mathcal Rf)
 =\partial_\rho\!\left[-2\rho^{1-N}A_0^n(fw'-wf')\right].
\]
The derivative has zero residue and \(w\mathcal R f=O(\rho^N)\).
The integrated spatial Laplacian vanishes. The second derivative of total curvature is
consequently
\begin{equation}\label{eq:8}
 \frac{2^{N-1}((N-1)!)^2}{\nu}[\rho^{N-1}]
 A_0^n\Theta'(\nu f^2/2-\rho f f').
\end{equation}
On a volume-preserving path \(J(g,1)\) has this Hessian times \(a/2\).

Use \(u=2\rho/A_0^2,\ C=(1-\rho/2)/A_0=\sqrt{1-u}\) in this calculation and in
Section~\ref{sec:6}. From now through \eqref{eq:10}, \(H\)
denotes the scalar series \(-A_0^2\Theta'\) associated with the
eigenvalue \(x\). Put
\[
 G={}_3F_2(v-N,1-N-v,1/2-N;1-2N,1-N;u)\pmod{u^N}.
\]
Substituting \(f=A_0^\nu F(u)\) gives the Gauss equation with
upper parameters \((v-N)/2,(1-N-v)/2\). Their sum plus \(1/2\)
is the lower parameter \(1-N\). Thus
\href{https://dlmf.nist.gov/16.12.E2}{Clausen's square identity}
gives \(F^2=G\) and \(A_0^nf^2=A_0^{2N}G\). Continuation in the
parameters is legitimate coefficient by coefficient through
degree \(N-1\), before the first zero denominator. Substitution into
\eqref{eq:8}, using
\(du/d\rho=2C/A_0^2\), writes the negative of \eqref{eq:8} as
\[
 \frac{4^{N-1}((N-1)!)^2}{2\nu}
 [u^{N-1}]H\bigl(\nu G-u\partial_u G\bigr).
\]
Since \(\nu-(N-1)=1-v\), moving \(u\partial_u\) gives
\begin{equation}\label{eq:9}
 \begin{gathered}
 C_{N,n} b_N(x),\qquad C_{N,n}=\frac N2(v-N+1)_{N-1}(v+1)_{N-1},\\
 b_N(x)=\frac{[u^{N-1}]G(u)(u\partial_u+1-v)H(u)}
 {(1-v)[u^{N-1}]G(u)} .
\end{gathered}
\end{equation}
Here \((b)_j\) denotes the rising factorial. The coefficient ratio multiplying
\([u^k]H\) in~\eqref{eq:9} is
\begin{equation}\label{eq:10}
 \frac{(1-N)_k(1+N)_k}{(2-v)_k(1+v)_k}
 \frac{k!}{(3/2)_k}\frac{k+1-v}{1-v},\quad 0\le k<N.
\end{equation}
It is positive. The derivatives \(\psi_j=\psi^{(j)}(0)\) start at \(1,x/(n-2)\) and satisfy
\[
 (n-2j-2)\psi_{j+1}=(2j^2+x)\psi_j+
 j(j-1)(2j+n-2)\psi_{j-1}/4.
\]
Thus \eqref{eq:7} and the positive inverse series \(\rho=(u/2)(1+\rho/2)^2\) imply
positivity. In fact \(\psi_j\) has degree \(j\)
with positive leading coefficient. In \(H'(\rho)=A_0^2(\psi')^2\),
the coefficient of \(\rho^{N-2}\) has degree \(N\) with positive
leading coefficient, and lower coefficients have smaller degree.
The nonzero linear term of \(\rho(u)\) preserves this conclusion
for \([u^{N-1}]H\). This proves \eqref{eq:6}.
\end{proof}

\section{The dilation form and its angular decomposition}\label{sec:4}

Let \(E_0=x\cdot\partial\) act on matrix entries and set
\[
 \mathcal D(H)=\mathcal B(H,E_0H).
\]
For a homogeneous \(H\) of degree \(d\), this is simply
\(d\mathcal B(H,H)>0\) if \(H\ne0\) in the quotient. Different
degrees interact because the symmetric matrix of \(\mathcal D\)
weights the pairing of degrees \(d,d'\) by \((d+d')/2\).
Positivity of \(\mathcal B\) alone gives no sign for this
weighted matrix. We separate angular types, then fix the highest
coefficient in each type and allow all lower ones to vary.
The first negative minimum determines \(D\).

\subsection{Three families of angular tensors}
We use a common normalization of angular measure in the three
families below. In particular we may use probability measure.

On \(\mathbb S^{n-1}\) write \(\gamma\) for the metric and use
\[
 \kappa=k(k+n-2),\quad M=\kappa-n+1,\quad B=(n-2)M/(n-1).
\]
Here \(B\) is an angular normalization and \(\kappa\) a spherical
eigenvalue. The three angular tensors are \(T\), \(V(b)=\nabla_i b_j+\nabla_j b_i\),
\(S(Y)=\nabla^2Y+\kappa Y\gamma/(n-1)\). The data are respectively a TT harmonic, a
divergence-free tangent vector harmonic and a scalar harmonic of degree \(k\ge2\). They
are restrictions of componentwise harmonic homogeneous polynomials of degree \(k\) in
the ambient Cartesian frame. Their nonnegative rough
eigenvalues are \(\kappa-2,\kappa-1,\kappa\) by differentiation of the tangent
projections. For unit data the squared angular norms are \(1,2M,\kappa B\), since the
last two divergences are \(-Mb,-B\,dY\) by commuting derivatives.
\begin{lemma}[Angular decomposition]\label{lem:angular}
In the orthonormal polar frame the space \(J_d\) is the orthogonal sum
on the unit sphere of the tensors
\(r^d T,\ r^d V(b),\ r^d S(Y)\), respectively, with
\[
 d=k+s+2j,\qquad s=0,1,2\ \text{respectively},\qquad k\ge2,\qquad j\ge0 .
\]
\end{lemma}

\begin{proof} The last two families are polynomial because the tangential trace-free
projections of the symmetrized flat derivative and flat Hessian become polynomial on
multiplying by \(r^2,r^4\), respectively (use \(x\cdot b=0\)). For \(H\in J_d\) its flat
divergence is tangential of degree \(d-1\), and the double divergence has degree
\(d-2\). Their angular restrictions are the angular divergences, by trace-freeness and
tangency. Remove the scalar components using harmonic decomposition of the double
divergence. Degrees zero and one pair to zero by the adjoint trace-free Hessian. The
remaining divergence decomposes into tangent divergence-free harmonics, with no Killing
component, so remove the vector terms.

Finally decompose the TT remainder componentwise into harmonics. In these last two
applications taking the flat Laplacian preserves zero divergence and tangency by
\(\Delta(x\cdot H)=x\cdot\Delta H+2\operatorname{div}H\). Hence harmonic projection by
powers of \(r^2,\Delta\) preserves both properties. There is no constant or linear
tangential symmetric TT polynomial, by symmetry and contraction with \(x\). This proves
exhaustion and orthogonality by integration by parts. It also shows there is no trivial
or standard \(O(n)\) summand in \(J_d\) (alternatively contract the indices of the
harmonic data with Kronecker deltas).

In particular \(J_2\) consists of \(\Phi(W)_{ij}=W_{i l j m}x_lx_m\) for algebraic Weyl
tensors, by the normal-coordinate curvature formula or polarization of the quadratic
tangency condition.
\end{proof}

\subsection{Reconstruction on the round sphere}

We now pass from the angular sphere \(\mathbb S^{n-1}\) to
the compactifying sphere \(\mathbb S^n\). Write
\(g_c=d\phi^2+s_0^2\gamma\), \(z=\cos\phi\), \(s_0=\sin\phi\)
and \(r=\tan(\phi/2)\). Throughout this reconstruction
\(t=s_0^2=1-z^2\). Put
\[
 \begin{gathered}
 w_k=t^{v+k-1},\qquad A_k=-t\partial_z^2+(n+2k)z\partial_z+k(k+n-1),\\
 P=-t\partial_z+(n+k-2)z,\qquad P_V=P+z .
\end{gathered}
\]
The TT reconstruction from \(f(z)\) has the following covariant
components in polar coordinates. The factor in the last scalar entry
is \(D_S f=(P^2/\kappa-1/(n-1))f/B\).
\[
 \renewcommand{\arraystretch}{1.2}
 \begin{array}{c|ccc}
 & \phi\phi & \phi i & ij\\ \hline
 T&0&0&s_0^{k+2}fT\\
 V&0&s_0^k f b&s_0^{k+1}(P_V f)V(b)/M\\
 S&s_0^{k-2} fY&s_0^{k-1}(Pf)dY/\kappa&
 s_0^k[-fY\gamma/(n-1)+(D_S f) S(Y)]
 \end{array}
\]
Indeed, for \(h_{\phi\phi}=uY,\ h_{\phi i}=b_0Y_i\) and
\(h_{ij}=t(c_0Y\gamma+d_0S)\), the TT equations are
\[
 c_0=-\frac{u}{n-1},\quad
 \frac{\kappa b_0}{t}=u'+n\cot\phi\,u,\quad
 B d_0=b_0'+(n-1)\cot\phi\,b_0+c_0 ,
\]
where the prime denotes \(\partial_\phi\). The vector equation is
\(M d_0=b_0'+(n-1)\cot\phi\,b_0\). These equations give the table
and uniqueness within each angular space.

The same decomposition on a sphere for smooth angular fields follows by scalar harmonic
expansion, solving for the two divergences and using componentwise harmonics on the
remaining TT fields. Low scalar and vector degrees have zero trace-free angular forcing and
do not pair with the data.

For the three reconstructions \(R_s\) one has
\begin{equation}\label{eq:11}
 \begin{gathered}
 \mathcal A R_s=R_s A_k,\qquad R_s^*R_s=c_s W_s(A_k),\\
 (c_0,c_1,c_2)=(1,2/M,1/(\kappa B)),\qquad
 (W_0,W_1,W_2)=(1,X,X(X+n-2)).
\end{gathered}
\end{equation}
The adjoint uses \(w_k dz\). To check the first identity use \(\Gamma^\phi_{ij}=-s_0
z\gamma_{ij},\ \Gamma^i_{\phi j}=\cot\phi\,\delta^i_j\). The independent components of
\(\mathcal A\), after the TT substitutions, are
\[
 -b_0''-(n-1)\cot\phi\,b_0'+\kappa b_0/t
 \quad(V),\qquad
 -u''-(n+3)\cot\phi\,u'+(\kappa/t-2n\cot^2\phi+2)u
 \quad(S).
\]
For the tensor slot the operator on the orthonormal coefficient is the displayed vector
operator. Substituting the powers of \(s_0\) gives \(A_k\). The other components follow
from TT since the round rough Laplacian preserves TT by the constant curvature
commutator. In these computations the only operations on the angular tensors, besides
their rough Laplacians and traces, are gradient, symmetrized derivative and divergence.
The displayed angular eigenvalue and divergence relations keep the result in the same
sector.

For the norm check, in weights \(w_k/t,w_k/t^2\) respectively the adjoints are
\(P_V^*=t\partial_z-(k-1)z,\ P^*=t\partial_z-(k-2)z\). On expanding, one gets
\[
 \begin{aligned}
 P_V^*P_V+M&=t A_k,\\
 \big((P^*)^2-\tfrac{\kappa}{n-1}\big)
 \big(P^2-\tfrac{\kappa}{n-1}\big)
 +2B P^*P+\tfrac{n\kappa B}{n-1}&=t^2 A_k(A_k+n-2).
\end{aligned}
\]
These are precisely the squared component sums after division by \(c_s\). Integration
first on compact supports suffices.

For the rational profiles below the reconstructed components in an
orthonormal frame have size \(O(s_0^{k-s})\) at the regular pole and
each derivative costs at most one inverse power of pole distance,
by the reconstruction formulas. At the other pole the reconstructed tensors and their
differentiated bounds are \(O(r_{\rm pole}^{-d-j'})\) at derivative order \(j'\), since
\(s_0^{k-s} f=O(r_{\rm pole}^{-d})\). Equivalently one may approximate the radial
functions by cutting off both ends in~\eqref{eq:11}. At the regular end the cost is
bounded by a constant times \(\epsilon^{a+k-s}\) in \(H^N\), at the other by
\(O(\epsilon^{a-d})\). The squared norms with inserted powers of \(A_k\) obey the same
cutoff bounds by derivative counting. This also justifies using weak TT projections,
first testing away from the poles. Indeed one can cut off the determining component of a
smooth TT
test, then reconstruct the remaining entries. Its orthonormal components
and scaled derivatives are bounded at each pole, and the derivatives
of the cutoff in \(P,P_V\) are multiplied by \(t\). The annular
errors in that frame are bounded and tend to zero in \(L^2\).
Thus compactly supported profiles determine the projection.

\subsection{Projection of homogeneous data}
The reconstruction specifies the range of \(\Pi\). To find the
projection of a homogeneous tensor we pair it against those
reconstructed tests. The result has a finite expansion in the profiles
\[
 \Phi_j^k=(1-z)^j/(1+z)^{j+k}.
\]
On this basis \(A_k\) has three coefficients at positions \(j-1,j,j+1\)
\begin{equation}\label{eq:12}
 d_j=-j(v+k+j-1),\quad e_j=k(v-1)-2j(j+k),\quad u_j=(j+k)(v-j-1).
\end{equation}
Here the index on \(\Phi_j^k\) is unrelated to the Weyl polynomial \(\Phi(W)\). In the
tensor case the input of degree \(d=k+2j\) is already TT with this profile. In the other
cases the projection has profile \(\alpha_s\sum_{i\le j}C_{ij}\Phi_i^k\), with
\(C_{jj}=1\). For \(s=0\) take \(C=I,\alpha_0=1\). For \(s=1,2\) set \(y_j=u_j\) and
descend from \(i=j-1\) to zero by
\[
 y_i=0\ (s=1),\qquad y_i=-d_{i+1}y_{i+1}/u_{i+1}\ (s=2),
 \qquad C_{ij}=(y_i-d_{i+1}C_{i+1,j})/u_i.
\]
The actual multipliers for input \(r^d V(b),r^d S(Y)\) are
\begin{equation}\label{eq:13}
 \alpha_1=-Md/(2u_j),\qquad
 \alpha_2=\kappa B(d^2-\kappa/(n-1))/(4u_j u_{j+1}).
\end{equation}
Indeed pair the input with the table and integrate using the adjoints above. After
dividing by \(c_s\) the right sides of the equations for \(W_s(A_k)f\) are
\(-Md\,\Phi_j^k/(1+z)\) and \(\kappa B(d^2-\kappa/(n-1))\Phi_j^k/(1+z)^2\),
respectively. For instance \(P^*((1-z)^{j+2}(1+z)^{-k-j})=-d(1-z)^{j+2}(1+z)^{-k-j}\).

With \(X=r^2\), conjugate by \(2^{-k}(1+X)^k\). The two operators become
\((1+X)B_0,(1+X)^2 B_1 B_0\), where \(B_l X^i=d_i X^{i-1}+u_{i+l}X^i\), directly by
\eqref{eq:12}. This gives the recurrence and \eqref{eq:13}. Pairing with all smooth TT
tests characterizes the projection, and all multipliers are nonzero.

For clarity, in the scalar family the right side after conjugation
is \(\kappa B(d^2-\kappa/(n-1))X^j(1+X)^2/4\).
The diagonal coefficient of \(B_1B_0\) is \(u_j u_{j+1}\), and
\[
 4u_j u_{j+1}=(j+k)(j+k+1)(n-2j-2)(n-2j-4).
\]
This fixes the normalization of the scalar cost in the axial test.

\subsection{Dilation matrices and the seven moments}

Within a fixed angular family, let \(C_i\) denote the radial
function given by the normalized column of index \(i\). Its
original metric degree is \(k+s+2i\). For \(0\le i,l\le j\) let
\begin{equation}\label{eq:14}
 M^{k,s}_{il}=(k+s+i+l)\,
 \frac{\langle C_i,W_s(A_k)b_N(A_k) C_l\rangle_{w_k}}
 {\|\Phi_0^2\|_{w_2}^2}.
\end{equation}
Write \(P_{k,s,j}\) for the last pivot of this matrix in elimination
order \(0,1,\ldots,j\), without row exchanges.
The factor \(k+s+i+l\) is the mean of the two metric degrees.
Distinct angular families are orthogonal. In each family we
recover the original matrix for unit harmonic data by restoring
the common norm, multiplying by \(c_s\) and applying a diagonal
congruence with the multipliers in \eqref{eq:13}. Thus for a top
\emph{angular tensor} of squared norm one, the minimum over the
lower degrees, when their block is positive, is the last pivot
times
\begin{equation}\label{eq:15}
 1,\quad (d/(2u_j))^2,\quad
 ((d^2-\kappa/(n-1))/(4u_j u_{j+1}))^2,
\end{equation}
respectively, in common units. Indeed, in a symmetric block
\(\left(\begin{smallmatrix}A&b\\ b^t&c_0\end{smallmatrix}\right)\)
with \(A>0\), fixing the last coefficient \(t_0\) gives the minimizer
\(-A^{-1}b\,t_0\) and cost \((c_0-b^t A^{-1}b)t_0^2\).
Dividing \(c_s\alpha_s^2\) by the squared angular norm gives \eqref{eq:15}.

To evaluate all the matrices with the same moments we use the
angular transfer of \cite[Lemma~4.3 and Proposition~4.4]{GKWamb}
and the scalar pairing of \cite[Proposition~4.6 and Appendix~B.1]{GKWamb}.
The identities are
\[
 \partial_z A_k=A_{k+1}\partial_z,\quad
 \partial_z^*\partial_z=A_k-k(k+n-1),\quad
 \partial_z\Phi_j^k=-j\Phi_{j-1}^{k+1}-(j+k)\Phi_j^{k+1}.
\]
These follow by differentiation with the two weights. Undo the triangular derivative
maps from \(k\) down to 2 on both columns and insert \(\prod_{l=2}^{k-1}(A_2-l(l+n-1))\)
on one. On factoring out \(\Phi_0^2\), use the variable \(X=r^2\), the probability
measure \(X^{v+1}(1+X)^{-2v}dX/\mathrm B(v+2,v-2)\), and the operator \(A\) of
\eqref{eq:12} for \(k=2\) on monomials. Write
\[
 m_j=\langle 1,b_N(A)X^j\rangle,\quad B_{il}=\langle X^i,b_N(A)X^l\rangle .
\]
With \(B_{0l}=m_l\), \eqref{eq:12} and symmetry give
\[
 u_i B_{i+1,l}=d_l B_{i,l-1}+(e_l-e_i)B_{il}
                +u_l B_{i,l+1}-d_i B_{i-1,l}.
\]
The TT projection in \eqref{eq:6} leaves the full radial operator
in this pairing. Compressing \(A_k\) to the span of the input
profiles before taking powers would lose, already in \(A_k^2\),
the contribution \(u_jd_{j+1}\) from the path \(j\to j+1\to j\).
At \((N,n)=(3,27)\) even the zeroth moment changes if one replaces
\(A\) by its first diagonal entry. The largest necessary moment index is
\(2j+k-2+s=d-2\le6\), since each extra factor costs one index. Even after applying
\(b_N\), the largest power
in the beta integral is at most \(N+d-2<v-2\). This is the strict
integrability condition \(d<a\) and justifies the preceding transfers
by integration by parts.

\section{Minimization with an axial constraint}\label{sec:5}

We return to Euclidean coordinates \(x=(t,y)\), with \(t\) the
signed distance along a fixed axis. The two tests have the same
lower variables. Indeed, the symmetry forced by accumulation
concerns the first nonzero Weyl derivative at the limiting point.
The lower coefficients at the moving centers tend to zero before
rescaling, but their rescaled limits can contribute to the form.
We therefore minimize over all of them. A strictly positive
minimum rules out every limiting profile with that top coefficient.

Call a top coefficient \(H_D\) admissible along an axis if
\(\partial_t W'[H_D]=0\) in coordinates \((t,y)\) with that unit axis. It then has a
representative independent of \(t\) modulo gauge. Indeed \(\partial_t H_D\) is gauge by
Section~\ref{sec:2}, and one integrates the vector and scalar gauge polynomials in
\(t\). All the forms below are taken on the degreewise normal representatives.

\begin{proposition}[Two sign tests]\label{prop:sign}
For \(D\) and \(\sigma\) in Section~\ref{sec:1} the following statements hold.
\begin{enumerate}

\item The unrestricted dilation form \(\mathcal D\) through \(D-1\) is positive and
through \(D\) has precisely one negative pivot type, \(P_{2,0,D/2-1}\).
\item For \(\sigma>0\), an axially independent top \( |y|^{D-2}\Phi(W)(y)\) with any
nonzero transverse Weyl tensor permits negative form after choice of lower terms.
\item For \(\sigma<0\) the form through \(D\) is positive definite
on the subspace whose top coefficient is admissible along a fixed
axis, for every choice of axis.
\end{enumerate}
\end{proposition}

We derive the constrained costs here and prove their signs in
Section~\ref{sec:6}. The asymmetry between the last two assertions
is important. A single transverse Weyl tensor can give a negative
direction. Positivity requires control of every component of the
negative angular space after the axis has been fixed.

\subsection{The transverse Weyl component}
In this section \(m_0=D/2-1\) is a radial index. For the transverse Weyl
top the angular tensor at radius one is \((1-t^2)^{m_0}\Phi(W)\). It is tangential,
trace-free and divergence-free. Its harmonic expansion uses the orthogonal polynomials
of \(x=t^2\) under the beta distribution with parameters \(\alpha=1/2,\beta=(n+3)/2\),
since the squared transverse quadratic contributes \((1-t^2)^2\). The component of
polynomial degree \(j\) is in angular degree \(2+2j\). This follows also by applying the
flat Laplacian to polynomials in \(t,|y|^2\) times the harmonic quadratic. By the
Rodrigues formula the squared projection weights of \((1-x)^{m_0}\) are
\[
 w_j=\binom{m_0}{j}^2
 \frac{(\alpha)_j(\beta)_j j!}
 {(\alpha+\beta)_{2j}(\alpha+\beta+j-1)_j}
 \left(\frac{(\beta+j)_{m_0-j}}{(\alpha+\beta+2j)_{m_0-j}}\right)^2 .
\]
Indeed the monic Rodrigues numerator is the \(j\)-th derivative of
\(x^{\alpha+j-1}(1-x)^{\beta+j-1}\) divided by the weight and by
\((-1)^j(\alpha+\beta+j-1)_j\). Integrating by parts against \(x^j\) gives the norm and
against \((1-x)^{m_0}\) gives the stated ratio. Hence the axial test is
\begin{equation}\label{eq:16}
 S_D=\sum_{j=0}^{m_0}w_jP_{2+2j,0,m_0-j}.
\end{equation}
The minimizing lower terms are multiples of \(\Phi(W)\) by
polynomials in \(t^2,|y|^2\) and are TT after compactification.

For example, at \(D=4\) the factor \(1-t^2\) forces a degree-four
harmonic to accompany the degree-two harmonic. At \(n=52\), writing
\(T=P_{2,0,1}\) and \(E=P_{4,0,0}\), the weights give
\(S_4/w_0=T+2E/(55\cdot58)\). The second term is positive.
For \(N=3\) it more than offsets the negative first term
(Section~\ref{sec:witness}). To deduce vanishing we must still
exclude a negative direction of a different transverse type.

\subsection{The remaining transverse components}

Write \(p_0=n-1,\ q=n-2\). The negative pivot multiplies the
squared norm of the projection onto the \emph{whole} quadratic
TT space \(J_2\). Under the stabilizer \(O(p_0)\) of the axis this
Weyl module splits into a transverse Weyl tensor, a trace-free
hook \((2,1)\) and a trace-free symmetric two-tensor. Indeed split the curvature components according
to zero, one and two axial indices. The two-axis component is symmetric trace-free and
determines the transverse Ricci traces, and the one-axis component has the cyclic and
trace relations of the hook.

The hook may equivalently be written as a tangential harmonic quadratic vector field \(b(y)\)
by symmetrizing the two contracted indices, invertible by the cyclic identity. The
symmetric two-tensor is \(E\) with \(Y(y)=E(y,y)\).

We use the orthogonal invariant tensor theorem in its elementary
stable range. Indeed the tensors defining the equivariant maps
below have at most \(D+2+4\le14\) transverse indices, fewer than
\(p_0\). One may first extend from a data subspace by orthogonal
projection. Reflections force each index of a nonzero invariant
component to occur an even number of times. Subtract a linear
combination of products of Kronecker deltas matching all components
in which each index occurs twice. This is possible since such a
component selects just one pairing and permutations of the axes
preserve its value. If an index occurs \(2b>2\) times, rotate its
basis vector through \(\pi/4\) towards an unused one. In the
multilinear expansion the mixed terms vanish by descending induction
on the number of distinct indices. The two pure terms give
\(2^{1-b}\) times the original component, so it too vanishes.

Given an equivariant map into the gauge quotient, average a linear
lift over \(O(p_0)\) to obtain an equivariant lift. The pairings just described
therefore give all the equivariant images of the three data spaces
in the \(t\)-independent degree \(D\) matrices. Modulo gauge they
are spanned by
\begin{equation}\label{eq:17}
 \begin{array}{ll}
 W & |y|^{D-2}\Phi(W),\\
 b & H_{ti}=|y|^{D-2}b_i(y),\\
 E & H_{tt}=|y|^{D-2}Y(y),\qquad H_{ij}=|y|^D E_{ij}.
\end{array}
\end{equation}
Unspecified entries vanish except by symmetry. Indeed traces of the data vanish. For the
Weyl input each skew pair needs a free index. For the hook the contraction against three
copies of \(y\) vanishes and parity requires one free transverse index. For \(E\) the
extra possibilities are a transverse trace times \(Y\), \(y\odot Ey\) and \(yy\,Y\)
times radial powers. First eliminate the \(yy\,Y\) term with the
symmetrized derivative of \(|y|^{D-2}yY\), then the \(y\odot Ey\)
term with that of \(|y|^D Ey\). A full trace removes the remaining
transverse trace at the cost of changing \(H_{tt}\). This gives
the two displayed copies.

The three data modules are mutually inequivalent with scalar invariant endomorphisms, by
the same contractions, skew symmetries and cyclic identity. A pairing
between different ranks either has odd total rank or takes an internal
trace and hence vanishes. Contracting two hooks or two
Weyl tensors in permuted orders reduces by the cyclic identity to a multiple of the
ordinary pairing.

To see why this list suffices, equip the admissible top
coefficients modulo gauge with an invariant inner product.
Let \(P\) project their normal representatives onto the quadratic
TT angular space. Its adjoint maps each of the three summands of
\(J_2\) into the span of \eqref{eq:17}. On the orthogonal complement
of that span, \(P\) therefore vanishes. The self-adjoint map of the
minimized form preserves the span as well, since its composition
with any equivariant image is another such image. Thus there are
no mixed terms with the complement, where all remaining costs are
positive.

For \(H_D\) in \eqref{eq:17} we must keep the full squared norm
of \(P(H_D)\).
Each transverse type occurs just once in its target, so one
nonzero equivariant family of quadratic TT tests per type captures
the entire negative contribution. We may then drop positive
angular costs to obtain a lower bound. The two symmetric inputs
must still be tested together.

\subsection{A lower bound for the hook and symmetric components}

Suppress \(r^D\), write an input in orthonormal polar components \((a_0,b_0,c_0)\), and
let \(\langle\ ,\ \rangle\) denote angular integration. Pair its normal representative
with a TT tensor by pairing \(c_0\) directly. With \(V(u)\) the pairing is
\[
 \langle c_0,V(u)\rangle-2M\langle b_0,u\rangle/D.
\]
For the scalar tests with \(2\le k\le D-2\) (we retain only \(k=2\)
here), \(D^2>\kappa/p_0\) and the pairing with \(S(f)\) is
\begin{equation}\label{eq:18}
 \begin{aligned}
 &\langle c_0,S(f)\rangle-\frac{2B}{D}\langle b_0,df\rangle\\
 &\quad+\frac{2B\kappa}{D}\,
 \frac{D\langle a_0-\tr c_0/p_0,f\rangle/2-
 \langle b_0,df\rangle/p_0}{D^2-\kappa/p_0}.
\end{aligned}
\end{equation}
In fact subtract a Lie derivative of \(r^{D+1}(F,Z_0)\) and a trace. The cross equation
gives \(DZ_0=b_0-dF\) and the radial minus mean tangential equation is \(2D
F-2\operatorname{div} Z_0/p_0=a_0-\operatorname{tr} c_0/p_0\). This gives \eqref{eq:18}.

Keep the TT degree \(2\), vector degree \(3\) and scalar degree \(2\)
terms. We denote these by \(T_2,V_3,S_2\) in the table. All the
discarded costs are nonnegative by the unrestricted pivot signs. In the next table a row
lists the pairing divided by the angular average of \(\sin^{D+2}\phi\), and the squared
norm of the angular test tensor. Use a unit transverse \(b\) or \(Y\) on \(\mathbb
S^q\), and \(z=\cos\phi=t\) on the unit sphere in \((t,y)\). Put
\[
 m'=D/2,\quad H_*=n+D-1,\quad e=2(D-2)/D,\quad
 f_*=\frac{2(D-2)(n+D)}{(D^2-2)n-D^2}.
\]

\begin{center}
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Input & Test & Normalized pairing & Squared norm\\
\midrule
Hook & \(T_2\) & \(-2\) & \(\frac{4(n-1)(n+1)}{n(n+2)}\)\\[4pt]
Hook & \(V_3\) & \(e\) & \(\frac{4(n-1)(n+1)}{n(n+4)}\)\\[4pt]
Symmetric & \(T_2\) & \(\big(1,-\frac{m'(n+1)}{H_*}\big)\)
 & \(\frac{3(n-2)(n-1)(n+1)}{n(n-3)(n+2)}\)\\[4pt]
Symmetric & \(V_3\) & \(-e\big(1,\frac{m'(n-1)}{H_*}\big)\) & \(\frac{8(n+1)}{n+4}\)\\[4pt]
Symmetric & \(S_2\) & \(f_*\big(1,\frac{m'(n^3-3n^2+n-1)}{H_*}\big)\)
 & \(\frac{2(n-2)(n+1)^2}{n+2}\)\\
\bottomrule
\end{tabular*}
\endgroup
\end{center}

The \(T_2\) tests are the vector and scalar reconstructions of Section~\ref{sec:4} in
dimension \(p_0\) with \(k=2\), profile 1. The \(V_3\) tests use, in orthonormal
components with \(s=\sin\phi\),
\[
 u=(0,s^2 z b),\qquad
 u=(s z Y,\ s((p_0+1)z^2-1)dY/(2p_0)).
\]
These are tangent divergence-free harmonic cubics, as follows by expressing the polar
unit vector as \((-s,z\theta)\), \(\theta=y/|y|\), and differentiating. The \(S_2\) test
uses \(s^2 Y\).

To verify the table, the hook has \(b_{0,\theta}=zs^D b,\ c_{0,\phi\theta}=-s^{D+1}b\).
The first symmetric input has
\((a_0,b_{0,\phi},c_{0,\phi\phi})=(z^2s^D,-zs^{D+1},s^{D+2})Y\). For the second they are
\((s^{D+2},zs^{D+1},z^2s^D)Y\) with additional entries
\[
 b_{0,\theta}=s^{D+1}dY/2,\quad c_{0,\phi\theta}=zs^D dY/2,\quad
 c_{0,\theta\theta}=s^D(S_{\mathbb S^q}(Y)/2-Y\gamma_q/q).
\]
Insert into \eqref{eq:18} and the preceding pairings, using \(\mathbb E s^{j+2}/\mathbb
E s^j=(n-1+j)/(n+j)\), \(z^2=1-s^2\), and the angular norms in Section~\ref{sec:4}. For
example the first hook pairing is \(-2\mathbb E s^{D+2}\) and its \(V_3\) pairing is
\(-2\mathbb E[s^{D+2}(2z^2-1+Mz^2/D)]\).

These prescriptions use orthonormal components also for the transverse angular
derivatives. For the scalar test \(f=s^2Y\) in~\eqref{eq:18}, its
\(\phi\phi,\phi\theta,\theta\theta\) trace-free Hessian entries are \(A
Y,z\,dY,S_{\mathbb S^q}(Y)-A Y\gamma_q/q\), where \(A=4z^2-2+2n s^2/p_0\). For the
symmetric-input \(V_3\) test the corresponding entries are
\(2(2z^2-1)Y,z(1-ns^2/p_0)dY,2h_0S_{\mathbb S^q}(Y)-2(2z^2-1)Y\gamma_q/q\), where
\(h_0=(nz^2-1)/(2p_0)\). After factoring even powers of \(s\), the remaining
expectations have degree at most two in \(z^2\).

Multiply each outer product of pairings by its pivot times \eqref{eq:15} divided by the
squared norm, and sum within each input type. Write \(R_\lambda\) for a row of the
pairing column and \(d_\lambda\)
for its squared norm in the last column. With
\(\beta_\lambda\) the pivot multiplied by \eqref{eq:15} for that row,
the two lower bounds are the scalar \(\mathfrak h\) and matrix
\(\mathfrak m\) given by
\[
 \mathfrak h=\sum_{\rm hook}\frac{\beta_\lambda}{d_\lambda}R_\lambda^2,
 \qquad
 \mathfrak m=\sum_{\rm symmetric}\frac{\beta_\lambda}{d_\lambda}
 R_\lambda^{\,t}R_\lambda .
\]
Here the common factor \((\mathbb E\sin^{D+2}\phi)^2\) has been removed.
The tabulated tests are orthogonal
between types and for orthogonal transverse data by angular integration. For
\(\sigma<0\) the scalar and both leading minors are strictly positive. This proves the
third assertion once the signs are established.

\section{The first loss of positivity}\label{sec:6}

The preceding reduction leaves two finite-dimensional questions.
How does the pairing vary with the order \(N\), and at which degree
does its dilation form first change sign? Transferring the angular
derivatives \emph{before} taking moments reduces the first question
to one beta recurrence. For the second, we keep the lower coefficients
as variables while \(N\) varies. Positivity is preserved under
positive combinations, as is negativity on a \emph{common} vector.
Minimizing separately at each order would obscure the latter fact.

We prove Proposition~\ref{prop:sign} below. For \(h\ge47\) a comparison
of three integrals suffices. For \(17\le h\le46\) the proof uses computer-assisted
comparisons of rational matrices. We specify the sums of squares
and the ranges of all indices. Section~\ref{sec:10} describes the
calculation and the checks shared by the two evaluations.

\subsection{A single beta recurrence}

Put \(\lambda_i=i(i+n-1)\), \(\delta_i=(v-i)^2-N^2\) and
\(\Delta_k=\prod_{i=1}^k\delta_i\), with empty products equal to one.
For \(2\le k<a\) write
\[
 T_k=\frac{\langle\Phi_0^k,b_N(A_k)\Phi_0^k\rangle_{w_k}}
                {\|\Phi_0^k\|_{w_k}^2}.
\]
These are positive by the angular transfer in Section~\ref{sec:4} and
\eqref{eq:6}. We claim that, starting with \(R_0=0\),
\begin{equation}\label{eq:19}
\begin{aligned}
 \delta_i R_i&=1-(i-1)(v-i)R_{i-1}\qquad (1\le i\le k),\\
 T_k&=\frac{k}{2(2k+1)}+\frac{k^2 v(2v-1)}{4(3/2)_k}\,S_k^*,\\
 S_k^*&=\sum_{i=1}^k(-1)^{k-i}\binom{k-1}{i-1}
 (v-k)_{k-i}(v-i+\tfrac12)_{i-1}R_i .
\end{aligned}
\end{equation}
In particular all spectral divisors are positive, since
\(\delta_i=(a-i)(v+N-i)\).

\begin{proof}
Use \(\zeta=-z\) and the variables \(C,u\) of Section~\ref{sec:3}.
The extension of \(\Phi_0^k=(1-\zeta)^{-k}\) in the first variation
equation is \((C-\zeta)^{-k}\). Indeed in \(C\) the equation is
\[
 ((1-C^2)\partial_C^2+(n-2)C\partial_C+A_k)\psi=0,
\]
and the two derivative terms cancel the action of \(A_k\).
Let \(H^{[k]}\) be the pairing of \(H\) in \eqref{eq:9} on this
profile, divided by its squared norm. In the polarized version of
\eqref{eq:7} the square of the derivative is the inner product of
the two differentiated extensions. The transfer is justified through
the needed orders by the cutoff estimates of Section~\ref{sec:4}.
Set \(b=v+k,\ p_*=2k+2\) and
\[
 J(C)=\int_{-1}^1(1-\zeta^2)^{b-1}(C-\zeta)^{-p_*}\,d\zeta,
 \qquad F(u)=\frac{J(C)}{C J(1)}.
\]
We need only derivatives at \(C=1\), taken from \(C>1\).
In particular there is no integration across a moving pole.
Through order \(N-2\) the most singular integrand at that endpoint
has exponent \(v-k-N-1>-1\). One may also do the integrations by
parts first for large \(v\) at fixed \(N\) and continue the resulting
beta ratios, which are rational and regular in the strict range.

By \eqref{eq:7}, \(dC/d\rho=-A_0^{-2}\) and \(du/d\rho=2C/A_0^2\),
\[
 H^{[k]}(0)=\frac{k(v-1)}{2(v-k-1)},\qquad
 \frac{dH^{[k]}}{du}
 =\frac{k^2(2v-1)(v-1)}{4(v-k-1)(v-k-2)} F(u).
\]
For the first identity use \(A_k\Phi_0^k=k(v-1)(1+X)\Phi_0^k\).
For the second, the squared derivative contributes \(k^2/(2C)\)
in the \(u\) variable. The remaining factor at zero is
\[
 \frac{J(1)}{\|\Phi_0^k\|_{w_k}^2}
 =\frac{\mathrm B(v+k,v-k-2)}{4\,\mathrm B(v+k,v-k)}
 =\frac{(2v-1)(2v-2)}{4(v-k-1)(v-k-2)} .
\]

Integrating the derivative in \(\zeta\) of
\((1-\zeta^2)^b(C-\zeta)^{-p_*-1}\) gives
\[
 (1-C^2)J''+2(b-p_*-1)CJ'+p_*(2b-p_*-1)J=0 .
\]
Substituting \(J=CJ(1)F\) gives \(F(0)=1\) and, for
\(f_r=[u^r]F\), \(0\le r<N-2\),
\[
 (r+1)(r+k+3-v)f_{r+1}=(r+2-v)(r+k+3/2)f_r .
\]
This one first-order recurrence accounts for the degree cancellation in
the moment calculation.

Write \(\omega_r=(1-N)_r(1+N)_r/((2-v)_r(1+v)_r)\).
Integrate the series once and apply \eqref{eq:10}. The result is
\begin{equation}\label{eq:20}
 T_k=\frac{k}{2(2k+1)}
   +\frac{k^2(2v-1)(v-k)_{k-1}}{4(3/2)_k}
    \sum_{r=0}^{N-1}\omega_r
     \frac{(r+3/2)_{k-1}}{\prod_{i=2}^{k+1}(v-r-i)} .
\end{equation}
Indeed for \(r\ge1\) use
\((2-v)_{r-1}/(k+3-v)_{r-1}=(2-v)_{k+1}/(r+1-v)_{k+1}\).
The factor \(r+1-v\) cancels, as does
\((3/2)_r\) against the extended half-integral product.
The added \(r=0\) term including the prefactor is
\(k^2(2v-1)/(2(2k+1)(v-k-1))\). Subtracting it from
\(H^{[k]}(0)\) gives exactly the constant displayed.

Gong, Kim and Wei \cite[Lemma~6.4 and Theorem~6.5]{GKWnon}
evaluate the radial entries by a polynomial telescoping equation.
For the transferred moments the denominators are nested, so one
can telescope successively. Set
\(B_i(r)=\prod_{t=2}^{i+1}(v-r-t)\), \(B_0=1\).
The ratio of consecutive \(\omega_r\)'s gives
\[
 \frac{\omega_r(r+v)}{B_{i-1}(r)}
 -\frac{\omega_{r+1}(r+1+v)}{B_{i-1}(r+1)}
 =\omega_r\left(\frac{\delta_i}{B_i(r)}
                   +\frac{i-1}{B_{i-1}(r)}\right).
\]
The left side sums to \(v/B_{i-1}(0)\) since \(\omega_N=0\).
Since \(B_{i-1}(0)=(v-i)B_{i-2}(0)\) for \(i\ge2\), the numbers
\[
 R_i=\frac{B_{i-1}(0)}{v}\sum_{r=0}^{N-1}\frac{\omega_r}{B_i(r)}
\]
satisfy the recurrence in \eqref{eq:19}, with the second term absent
at \(i=1\). Here \(B_i(r)>0\) for \(r<N\), and even
\(B_{i-1}(N)>0\), since \(v>N+k\). Finally
\[
 (r+3/2)_{k-1}=\sum_{i=1}^k(-1)^{k-i}\binom{k-1}{i-1}
 (v-i+\tfrac12)_{i-1}\frac{B_k(r)}{B_i(r)} .
\]
Indeed put \(t=v-r-k-1\). The quotient is \((t)_{k-i}\), and
\((r+3/2)_{k-1}=(-1)^{k-1}(t+3/2-v)_{k-1}\).
Expand the latter by the binomial formula for rising factorials.
Substitution proves the claim.
\end{proof}

\subsection{Recovering all seven moments}

For a polynomial \(f\), let \(\mathfrak L_k(f)\) pair
\(f(A_k)b_N(A_k)\) on \(\Phi_0^k\), now divided by
\(\|\Phi_0^2\|_{w_2}^2\). In degrees \(l-k\) with \(k\le l<a\),
\[
 p_{k,l}(x)=\prod_{r=k}^{l-1}(x-\lambda_r),\qquad
 \mathfrak L_k(p_{k,l})=(k)_{l-k}^2
 \frac{(v+2)_{l-2}}{(v-l)_{l-2}} T_l .
\]
Indeed \(\partial_z\Phi_0^k=-k\Phi_0^{k+1}\). Transfer one derivative
at a time and use the ratio of the beta norms. Multiplication by
\(x\) in this basis is just \(x p_{k,l}=p_{k,l+1}+\lambda_l p_{k,l}\).

Put \(U_{k,i}=(k)_i(v-i)_i\). With \(d_i,e_i,u_i\) from
\eqref{eq:12}, take \(q_{k,0}=1\) and
\[
 q_{k,i+1}=(x-e_i)q_{k,i}-d_i u_{i-1}q_{k,i-1}
\]
with the last term omitted at zero. Then
\(q_{k,i}(A_k)\Phi_0^k=U_{k,i}\Phi_i^k\). In particular
\(m_j=\mathfrak L_2(q_{2,j})/U_{2,j}\). This computes the moments directly from
\eqref{eq:19}.

It also explains the summand degree in the angular-degree-two
calculation. After removing \(\omega_r\) in \eqref{eq:20}, put all
terms for \(m_j\) over \(B_{j+2}(r)\). The contribution of \(T_l\)
has numerator proportional to
\[
 (r+3/2)_{l-1}\prod_{i=l+2}^{j+3}(v-r-i).
\]
Its degree in \(r\) is at most \((l-1)+(j+2-l)=j+1\).
This works for each index separately, since angular transfer
commutes with every coefficient of the spectral polynomial in
\eqref{eq:9}.

\begin{lemma}[Bounded degree of the moments]\label{lem:moments}
For \(0\le j\le6\) the cleared moment in~\eqref{eq:21} is a polynomial
in \(v,N^2\) of degree at most \(j+2\) in \(N^2\) and total degree
at most \(4j+12\) in \(v,N\).
\end{lemma}
\begin{proof}
By \eqref{eq:19}, \(\Delta_k T_k\) is polynomial in \(v,N^2\)
of degree at most \(k\) in \(N^2\). Its total degree is at most
\(2k\). To see the cancellation without expanding, let \(v=tN\)
for any fixed integer \(t\ge3\) and let \(N\) tend to infinity through integers.
In \eqref{eq:20} consecutive weights have ratio
\((N^2-(r+1)^2)/((v-r-2)(v+r+1))\), uniformly bounded by a
constant less than one for large \(N\). The prefactor is \(O_k(v^k)\)
and \(B_k(r)\) is bounded below by a fixed multiple of \(v^k\).
Summing a geometric sequence times \((1+r)^{k-1}\) gives \(T_k=O_k(1)\).
If the total degree exceeded \(2k\), the leading homogeneous part
would vanish on infinitely many distinct rays, a contradiction.

In the \(p_{2,l}\) basis the coefficient of \(p_{2,l}\) in \(q_{2,j}\)
has degree at most \(j+2-l\) in \(v\), by the two recurrences.
Consequently \((v-j)_j(v-j-2)_j\Delta_{j+2}m_j\) is polynomial
of total degree at most \(4j+4\) and degree at most \(j+2\) in \(N^2\).
In particular this proves the stated bounds for
\begin{equation}\label{eq:21}
 V_j D_j m_j,\qquad D_j=\Delta_{j+2},\qquad
 V_j=(2v-1)(2v)_4(v-1)(v-j)_j(v-j-3)_{j+2}.
\end{equation}
The extra factor is \((2v-1)(2v)_4(v-1)(v-j-3)(v-2)\), of degree eight. All divisors are positive for
\(v>N+j+2\) in the stated order range.
\end{proof}

\subsection{The constrained square completion}\label{sec:squares}

We return to the radial index \(m_0=D/2-1\) of \eqref{eq:16}
and write \(T=P_{2,0,m_0}\) for the potentially negative pivot.
For a block with lower-degree part \(A>0\) and last coordinate \(t\),
\[
 \begin{pmatrix}z\\ t\end{pmatrix}^{\!t}\begin{pmatrix}A&b\\ b^t&c_0\end{pmatrix}\begin{pmatrix}z\\ t\end{pmatrix}
 =(z+A^{-1}bt)^t A(z+A^{-1}bt)+(c_0-b^t A^{-1}b)t^2 .
\]
Thus once the blocks other than \((2,0)\) are positive and the
lower part in \((2,0)\) is positive, only \(T\) can be negative.
Identifying the last coordinates in the transverse Weyl blocks
after weighting by \(w_i\) leaves the single cost \(S_D\) of
\eqref{eq:16}. In particular \(S_D<0\) already implies \(T<0\).

Suppose \(T<0<S_D\). We give a convenient sufficient condition for the
remaining two types, using the table in Section~\ref{sec:5}.
Here \(H\) denotes the positive contribution from the vector
harmonic in the normalized hook cost. Put
\[
 j=m_0-1,\quad V=P_{3,1,j},\quad Z=P_{2,2,j},\quad
 H=\frac{n+4}{4(n+2)}
   \left(\frac{eD}{(j+3)(n-2j-2)}\right)^2 V .
\]
It suffices that
\begin{equation*}
 H>-2T,\qquad Z\ge (D^2/4)V. \tag{S}\label{eq:sufficient}
\end{equation*}
Indeed the hook has cost a positive multiple of \(T+H\). For the
symmetric pair denote the three linear forms in the table by
\(x,y,z\) after removing the multipliers \(1,-e,f_*\). Their slopes give
\[
 x=(1+r)y-rz,\qquad r=2/(n(n-3)).
\]
The forms \(y,z\) are independent. Multiply the cost by the first
squared norm and write it as \(Tx^2+B y^2+C z^2\).
By \eqref{eq:15} and the table,
\[
 \begin{aligned}
 \frac{(1+r)^2 H}{B}&=\frac{2(n-2)(n-1)}{3n(n-3)}<1,\\
 \frac{C}{r^2 H}&=\frac{6 Z}{D^2 V}
 \frac{n(n-3)(n+2)(n+D)^2}{(n-D)^2(n-1)(n+1)(n+4)}>1 .
 \end{aligned}
\]
For the second inequality use \eqref{eq:sufficient} and
\(\frac32\frac{n-3}{n}\frac{n+2}{n+4}>1\) for \(n\ge27\).
After subtracting \((B-(1+r)^2H)y^2+(C-r^2H)z^2\) we are left with
\[
 (T+H/2)x^2+\tfrac H2\big((1+r)y+rz\big)^2 .
\]
This proves strict positivity even with all lower terms free.

For \(D=4\), \eqref{eq:sufficient} follows from \(T<0<S_4\) alone.
The letters \(B,C\) used above for the coefficients of the
squares now enter the triple of spectral moments
\[
 A=\mathfrak L_2(1),\quad B=\mathfrak L_2(p_{2,3}),\quad
 C=\mathfrak L_2(p_{2,4}),\quad E=P_{4,0,0}=C/9 .
\]
All three moments here are positive. Since
\(V=\mathfrak L_2(x(x-\lambda_2))=C+\lambda_3 B\) and
\(Z=4\mathfrak L_2(x(x+n-2))\), we have \(V>9E\) and \(Z>4V\).
For the second comparison use
\(Z-4V=4(n-2+\lambda_2)(B+\lambda_2 A)\).
The weight ratio \(w_1/w_0=2/((n+3)(n+6))\) now gives
\[
 H>\frac{4(n+4) E}{(n-2)^2(n+2)}
   >\frac{4E}{(n+3)(n+6)}>-2T .
\]

\subsection{The unbounded quadrant by integral comparison}\label{sec:quadrant}

Continue with \(D=4\). All other blocks are singletons, positive by
\eqref{eq:6}. Since \(\lambda_2-e_0=\lambda_3-\lambda_2=n+4\) at
\(k=2\), the determinant of \(M^{2,0}\) times \((n-2)^2\) equals
\[
 8AC-((n+4)A-3B)^2 .
\]
Indeed the first column is \((2A,3((n+4)A+B)/(n-2))^t\) and the
last diagonal entry is \(4((n+4)^2A+3(n+4)B+C)/(n-2)^2\).
Thus the signs of \(T,S_4\) are respectively the signs of
\begin{equation*}
 8-\chi,\quad 8+\varepsilon_n-\chi,\qquad
 \chi=\frac{((n+4)A-3B)^2}{AC},\quad
 \varepsilon_n=\frac{4(n-2)^2}{9(n+3)(n+6)} .\tag{Q}\label{eq:quartic}
\end{equation*}

Suppose \(a\ge47/2\). We compare the numerators of \(T_2,T_3,T_4\).
For each such \(k\) put \(t_k=v-k/2,\ z_k=N^2/t_k^2\) and
\(I_k(z)=\int_0^1(1-zy^2)^k\,dy\). The following short expansions
follow from \eqref{eq:19}. In each row use \(t=t_k,z=z_k\) and set
\(J_k=2\Delta_k T_k/(k t^{2k})\). Then
\[
\begin{aligned}
 J_2-I_2(z)&=-\frac{1+z}{3t^2}+\frac{2}{15t^4},\\
 J_3-I_3(z)&=\frac{-7/4-z/2+13z^2/20}{t^2}
             +\frac{87/80-13z/16}{t^4}+\frac{369}{2240t^6},\\
 J_4-I_4(z)&=\frac{-14/3+2z/3+2z^2-22z^3/21}{t^2}
              +\frac{107/15-10z/3+47z^2/15}{t^4}\\
 &\qquad-\frac{44/21+28z/9}{t^6}+\frac{32}{35t^8}.
\end{aligned}
\]
For example these expansions can be obtained by starting with
\(A_0'=0\), forming \(A_i'=\Delta_{i-1}-(i-1)(v-i)A_{i-1}'\)
and replacing \(\Delta_k R_i\) by
\(A_i'\prod_{r=i+1}^k\delta_r\) in \eqref{eq:19}. The terms of
order \(t^0\) are \(\sum_{l=0}^k\binom kl(-z)^l/(2l+1)\).

Now \(t\ge24\) and \(0<z<1\). In the last two rows the coefficient of
\(t^{-2}\) is at most \(-1\), and the remaining terms together are
at most \(12t^{-4}\). Hence for \(k=3,4\)
\[
 J_k\le I_k(z_k)-2/(3t_k^2)
 \le I_2(z_2)-2/(3t_2^2)\le J_2 .
\]
The middle inequality uses the order of the integrands pointwise.
Consequently, writing
\[
 F_k(v)=\frac{t_k^{2k}}{t_2^4
   \prod_{i=3}^k (v-i)(47/2-i)(2v-i-47/2)},
\]
we have, since \(N\le v-47/2\),
\[
 \begin{aligned}
 \frac{B}{(n+4)A}&=\frac{2T_3}{(v-3)T_2}\le3F_3(v),\\
 \frac{C}{(n+4)^2 A}
 &=\frac{9(v+3)T_4}{(v+2)(v-3)(v-4)T_2}
 \le18\frac{v+3}{v+2} F_4(v).
 \end{aligned}
\]
Both bounds decrease for \(v\ge53/2\). Indeed, up to constant
factors the denominator of \(F_k\) is a product of \(2k\) terms
\(v-b\), with four shifts \(1\) and the pairs
\(i,(i+47/2)/2\) for \(3\le i\le k\). Their mean exceeds \(k/2\),
so convexity of \(b\mapsto1/(v-b)\) gives the logarithmic derivative
comparison. At \(v=53/2\) the two bounds are less than \(17/125\)
and \(41/1000\), respectively. Thus
\[
 \chi>\frac{(1-3\cdot17/125)^2}{41/1000}>8+4/9>8+\varepsilon_n .
\]
This proves both negative signs on the entire quadrant.

\subsection{Positive combinations on the thirty strips}\label{sec:cones}

Fix \(17\le h\le46\) and use \(v=N+h/2\). We work with
polynomial matrices. The normalization of the columns matters here.
For a block ending at \(d=k+s+2j\) put
\[
 \Lambda_d=(v-d)_{d-2}\Delta_d,\qquad
 D_i^{k,j}=v^{j-i}U_{k,i},\qquad
 F_{k,s,j}=\Lambda_d\big[D_i^{k,j}M^{k,s}_{il}D_l^{k,j}\big]_{0\le i,l\le j}.
\]
All multipliers are positive. The factor \(v^{j-i}\) puts every
column at the same degree bound. We give the polynomial construction
explicitly so that no rational functions need be reduced.

Define the spectral column
\[
 c_i(x)=\sum_{r=0}^i\binom ir(s)_{i-r}(v+k+r)_{i-r}\,q_{k,r}(x).
\]
It represents \(U_{k,i} C_i\). Indeed descending from \(i\) to
\(r\) in Section~\ref{sec:4} gives
\(\prod_{l=r+1}^i(-d_l/u_{l-1})\) for the vector column and
\(i-r+1\) times this product for the scalar column. The latter
factor counts the equal contributions of the successive \(y_l\)'s.
The tensor case has just the top term. Hence
\[
 (F_{k,s,j})_{il}=(k+s+i+l)v^{2j-i-l}
 \Lambda_d\mathfrak L_k(c_i W_s c_l).
\]
To evaluate the functional, form a list indexed by \(k\le b\le d\)
\[
 a_b=(k)_{b-k}^2(v+2)_{b-2}(v-d)_{d-b}
      (\Delta_b T_b)\prod_{r=b+1}^d\delta_r .
\]
Record the first entry, replace the list simultaneously by
\(\lambda_b a_b+a_{b+1}\) dropping the last position, and repeat
until empty. The recorded values are \(\Lambda_d\mathfrak L_k(x^r)\),
\(0\le r\le d-k\), by the multiplication rule for \(p_{k,b}\).
Each initial entry has degree at most \(2d-2+b\) in \(N\), since
\(\delta_r\) is now linear. Thus the \(r\)-th recorded value has
degree at most \(2d-2+k+r\). As \(c_i\) has total degree at most
\(i\) in \(x,N\), each entry of \(F_{k,s,j}\) has degree at most
\(3d-2\).

For the axial condition we abbreviate the radial index \(D/2-1\)
to \(m\) throughout this subsection. The index counts the steps
from degree two to \(D\) in the tensor family. Set
\[
 E_m=(v+m+2)_{m-1}^2(v+2m+1)\prod_{r=0}^{m-1}(2v+3+2r).
\]
Form one quadratic form with independent lower vectors \(z_i\)
of lengths \(m-i\) and a common last coordinate \(t\) by setting
\begin{equation*}
 G_D=\sum_{i=0}^m E_m\frac{w_i}{w_0}
 \left(\frac{U_{2,m}}{U_{2+2i,m-i}}\right)^2
 F_{2+2i,0,m-i}[z_i,t]. \tag{A}\label{eq:arrow}
\end{equation*}
Here \(F[z,t]\) denotes evaluation of the form. The top coordinate
in the original block is \(U_{2+2i,m-i}t\). Thus when the lower
blocks are positive, minimizing in the \(z_i\)'s gives \(E_m\Lambda_D U_{2,m}^2 S_D t^2/w_0\).
For clarity, for \(i\ge1\) the weight ratio is
\[
 \frac{w_i}{w_0}
 =\binom mi^2\frac{(1/2)_i i!}{(v+3/2)_i}
 \frac{(v+2)_{i-1}(v+2i+1)}{(v+m+2)_i^2}.
\]
The last numerator factor cancels one copy of \(v+2m+1\) when
\(i=m\), and the ratio of the \(U\)'s is a constant times
\((v-m)_i\). Thus each multiplier in \eqref{eq:arrow} is polynomial
of degree \(3m-1\). The largest matrix has size seven and the
largest degree is \(3D-2+3m-1=30\) at \(D=8\).

It remains to control these polynomial forms on an entire interval
of orders. Endpoint signs alone would leave the intermediate
orders undecided. On an interval \([l,r]\) of Section~\ref{sec:1},
write a matrix
\(P(l+X)=\sum_{i=0}^b P_i X^i\), where \(b\) is the maximum entry
degree. Define the coefficient matrices by
\[
 B_j=\begin{cases}
 P_j & r=\infty,\\
 \displaystyle\sum_{i=0}^j\binom{b-i}{j-i}(r-l)^iP_i
       & l<r<\infty .
 \end{cases}
\]
For a singleton use only \(B_0=P(l)\). In the finite case these
are the coefficients of
\((1+X)^b P(l+(r-l)X/(1+X))\), with \(B_b=P(r)\).
The two substitutions express every matrix on the interval as a
positive multiple of a nonnegative combination of the \(B_j\)'s.
The combination is nontrivial also at the two endpoints.

Let \(D(B)\) retain just the diagonal and put \(\epsilon=10^{-7}\).
In the following two tests all coefficient diagonals are positive.
\begin{itemize}
\item In the positive test each \(B_j-\epsilon D(B_j)\) is positive
definite. Completing squares gives a sum of squares on the entire
interval, with the indicated diagonal term to spare.
\item In the negative test write
\(B_0=\left(\begin{smallmatrix}A&b_0\\ b_0^t&c\end{smallmatrix}\right)\)
with positive lower-degree block \(A\). Take
\(u=(-A^{-1}b_0,1)^t\). For \emph{every} coefficient we have
\(u^t(B_j+\epsilon D(B_j))u<0\). Thus this one choice at the
left endpoint gives strict negativity throughout, in the scaled
coordinates.
\end{itemize}

We apply these tests on the \(81\) nonempty intervals. On each
one set \(D=|\sigma|\), \(m=D/2-1\). For \(s=0,1,2\) and
\(2\le k\le D-s\) take \(j=\lfloor(D-k-s)/2\rfloor\), decreasing
\(j\) by one for \((k,s)=(2,0)\). This omits precisely the possible
negative direction. For \(j>0\) use the positive test on \(F_{k,s,j}\).
The blocks with \(j=0\) are positive by \eqref{eq:6}, and \(j<0\)
leaves no block. If \(\sigma>0\), use the negative test on \(G_D\).
If \(\sigma<0\), use the positive test on \(G_D\) and the negative
test on \(F_{2,0,m}\).

All \(5\,515\) coefficient matrices satisfy the stated rational
inequalities with the same \(\epsilon\). Each entry of the table
counts first the forms and then their coefficient matrices.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
\(h\)&Positive blocks&Positive \(G_D\)&Common negative vector\\
\midrule
\(17\)--\(24\)&\(186,\ 2484\)&\(6,\ 48\)&\(22,\ 402\)\\
\(25\)--\(46\)&\(126,\ 1722\)&\(17,\ 89\)&\(59,\ 770\)\\
\bottomrule
\end{tabular}
\end{center}

The comparisons in \eqref{eq:sufficient} remain for the negative
entries with \(D>4\). There are \(23\) pairs \((h,N)\), namely
\((17,18)\) for \(D=8\) and
\[
 (17,42\text{--}58),\quad (18,18\text{--}19),\quad
 (19,11),\quad (22,5),\quad (23,4)
\]
for \(D=6\). At each pair put \(j=D/2-2\). Take the final Schur
complements of \(F_{2,0,j+1},F_{3,1,j},F_{2,2,j}\) and divide each
by the square of its last \(U_{k,i}\). The three results are
\(\Lambda_D T,\Lambda_D V,\Lambda_D Z\), since all three blocks end
at degree \(D\). With this common positive factor retained, exact
comparison gives \(T<0\), \(H>-6T\) and \(Z>20V>0\).
These imply \eqref{eq:sufficient} since \(D^2/4\le16\).
Section~\ref{sec:10} gives the arithmetic for both tests.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:sign}]
On the strips the positive blocks include all their initial
subblocks. The one omitted coordinate is precisely the top
coordinate in the degree-two tensor family. For \(\sigma>0\) the
test on \(G_D\) gives \(S_D<0\), hence also \(T<0\).
For \(\sigma<0\) the two tests give \(T<0<S_D\), and the squares
in Section~\ref{sec:squares} handle the other transverse types.
Orthogonality and the gauge reduction of Section~\ref{sec:5}
then give positivity on the full constrained subspace for every
axis. Section~\ref{sec:quadrant} covers all remaining pairs.
\end{proof}

\subsection{The sixth-order sign reversal}\label{sec:witness}

At \((N,n)=(3,52)\), \eqref{eq:19} gives
\[
 T_2=\frac{6905}{6237},\qquad T_3=\frac{340423}{194040},\qquad
 T_4=\frac{311558}{125685}.
\]
Here \(A=T_2,\ B=4(28/23)T_3,\ C=36(28\cdot29)/(23\cdot22)\,T_4\).
Cross multiplication in \eqref{eq:quartic} gives
\[
 8<8+\frac{342}{1000}<\chi<8+\frac{343}{1000}
   <8+\frac{4\cdot50^2}{9\cdot55\cdot58}.
\]
Thus the quartic radial term lowers the form after minimization.
An axially independent quartic \(|y|^2\Phi(W)(y)\) instead carries
the multiplier \(1-t^2\) on the unit sphere. Its two squared
weights are
\[
 w_0=\frac{55^2}{56^2},\qquad w_1=\frac{2\cdot55}{56^2\cdot58}.
\]
The additional cost \(2E/(55\cdot58)\) in
\(S_4/w_0=T+2E/(55\cdot58)\) reverses the sign. The square
completion covers the hook and both symmetric inputs, including
all scalar and vector corrections. This is why \(\ell=2\) and
\(L=3\) in Corollary~\ref{cor:six}.

\section{Dilation and translation at a global maximum}\label{sec:7}

We now ask which of the polynomial directions just found can
occur at a peak. A local comparison with the bubble suffices.
We stop at first relative contact, or earlier at a prescribed
radius. At contact the exterior Green integral supplies a strictly
positive regular part. It contributes to the dilation flux at
order \(R^{-2a}\), whereas a translation differentiates on the
annulus at cost \(R^{-1}\) and its flux is \(O(R^{-2a-1})\).
After normalization this gives a sign for dilation and an equality
for each translation. We use the sign first to bound all lower
jets, then the equalities to compare successive centers. No
isolation, total volume bound, mass hypothesis or separation of
peaks is assumed.

\subsection{The inner limit}

Take a sequence with \(m_i\to\infty\). We first work at any
critical points \(x_i\) with \(u_i(x_i)\ge\kappa m_i\), using
\(\lambda=2u_i(x_i)^{-1/a}\asymp\mu_i\). Use \eqref{eq:4}
there, dividing the solutions by the conformal multiplier.
Drop the index when possible. In scaled coordinates write
\(V(y)=\lambda^a u_{\rm chart}(\lambda y)\) and
\(g_\lambda(y)=g_{\rm chart}(\lambda y)\). Thus
\(V(0)=2^a,\ \nabla V(0)=0,\ 0<V\le C_\kappa\).

Interior \(L^q\) estimates at arbitrary finite exponents, followed
by local regularity, give a subsequential limit \(V_\infty\), initially
in \(C^{2N-1}_{\rm loc}\). We identify it before using any decay
information. In Green representation the local scaled kernel is
\(\lambda^{2a}G(\lambda y,\lambda z)\), comparable with \(|y-z|^{-2a}\), converging off
the diagonal to \(c_*|y-z|^{-2a}\). The part from outside a ball of radius \(R\) in
scaled variables is positive and bounded at zero. On a fixed ball of radius \(K<R/2\)
its oscillation from the value at zero is bounded by \(C(K/R+\lambda K)\) times that
value, by the kernel bounds and positivity away from the diagonal. Passing first to a
subsequence on compact sets and then to \(R\to\infty\) gives a Riesz potential of the
limit's \(p\)-th power plus a nonnegative constant. In other words,
\[
 V_\infty(y)=c c_*\int_{\mathbb R^n}|y-z|^{-2a}V_\infty(z)^p\,dz+C_0,
 \qquad C_0\ge0 .
\]
The integral is positive since \(V_\infty(0)=2^a\), and \(C_0>0\)
would make it divergent. Thus \(C_0=0\).
The function \((c c_*)^{1/(p-1)}V_\infty\) is positive and
locally bounded. It solves the integral equation with unit
coefficient, Riesz order \(0<2N<n\) and critical exponent
\((n+2N)/(n-2N)\). The potential is finite at every point by
the preceding identity. The classification of Chen, Li and Ou
\cite{CLO}, in the locally bounded formulation of Li
\cite[Theorem~1.1]{Li}, therefore gives a bubble. Its differential and value
at zero give the center and scale, and the normalization in Section~\ref{sec:2}
gives \(V_\infty=U\). Strict positivity allows further interior
bootstrapping, in particular convergence through order \(2N\).

\subsection{Contact and the exterior contribution}

Choose \(D/a<\gamma<1\). The cap \(\lambda^{-\gamma}\)
lies in a shrinking coordinate ball and its inverse \(a\)-th
power is \(o(\lambda^D)\). Thus an exterior term of size comparable
to \(\lambda^D\) in the energy norm can arise only from actual
contact. Stop at the smaller of \(\lambda^{-\gamma}\) and the first
radius of contact \(|V/U-1|=1/2\). Denote it by \(R\to\infty\). Throughout this ball
\(V\asymp U\), and on closed subannuli away from the outer boundary the derivatives of
order \(j\le2N\) obey \(C_j r^{-2a-j}\) for \(r\ge1\) by annular scaling. Uniformly on
smaller balls the corresponding interior bounds also hold.

\begin{lemma}[Regular part at first contact]\label{lem:contact}
On \(0<|z|<1/3\), after passing to a subsequence,
\begin{equation}\label{eq:22}
 R^{2a}V(Rz)\ \longrightarrow\ F(z)=2^a |z|^{-2a}+H(z),
 \qquad (-\Delta)^NH=0,\qquad H(0)\ge0 .
\end{equation}
Here \(H\) is smooth across zero, and \(H(0)>0\) if the stopping radius is a contact
along the subsequence. The convergence holds in \(C^{2N-1}\) on compact subsets of the
punctured ball.
\end{lemma}
\begin{proof}
Split the Green integral at \(R/2\). The inside mass converges to \(\int c U^p\) by
domination, with \(c_*\int cU^p=2^a\) by the bubble formula. The part with \(|y|\)
comparable to \(R\) inside the split contributes \(O(R^{-2N})\) after scaling on fixed
annuli, by the bound on \(V^p\) and local kernel integrability.

The exterior contribution, multiplied by \(R^{2a}\), is bounded at zero by comparison at
\(z=e_1/4\), where the whole expression is bounded. Its derivatives are bounded on
smaller balls by the kernel estimates, or by the homogeneous equation and comparison. It
converges there to a nonnegative polyharmonic function. The convergence of the whole
expression on compact punctured subballs is in \(C^{2N-1}\) by interior estimates, since
the rescaled nonlinear coefficient is \(c R^{-2N}\).

Suppose the exterior value at zero tends to zero in this normalization. Then
\(\int_{R/2<|y|<4R}V^p=o(1)\) by kernel positivity. On \(3R/4<|y|<5R/4\) we have \(V\le
CR^{-a}\). Otherwise choose a point maximizing distance to the boundary of the larger
annulus times \(V^{1/a}\), tending to infinity. At that point of value \(M_0\), the ball
of radius \(M_0^{-1/a}\) lies in the annulus with \(V\le 2^a M_0\) by maximality.
Interior estimates after scaling imply \(V\ge M_0/2\) on a fixed fraction of the ball.
Its \(p\)-mass is at least \(c' M_0^{p-n/a}=c'/M_0\), bounded below since \(V\le C_\kappa\)
by the global height bound. This contradicts the vanishing mass.

On the annulus around the unit sphere the functions \(F_i(z)=R^{2a}V(Rz)\) now satisfy
uniformly elliptic linear equations with bounded potentials \(c R^{2N}V(Rz)^{p-1}\).
They are bounded in \(L^1\) there by Green representation. Indeed the sources inside
\(4R\) have bounded \(p\)-mass and the scaled singular kernel is uniformly integrable in
\(z\). The more distant contribution is bounded by its scaled value at zero times a
constant.

Thus the functions are locally bounded and equicontinuous near \(|z|=1\). One may use
the interior \(L^2\)-to-supremum estimate by \(L^q\) bootstrapping, then absorb
\(\|F_i\|_2\le\|F_i\|_\infty^{1/2}\|F_i\|_1^{1/2}\) on nested balls (the estimate costs
only a fixed power of the inverse gap).

The Green formula gives \(L^1\) convergence there to \(2^a |z|^{-2a}\) by the vanishing
annular mass and exterior tail. Uniform convergence contradicts contact. This proves the
strict assertion in~\eqref{eq:22}.
\end{proof}

\subsection{Normalization and the linearized error}

The regular part \(H\) of \eqref{eq:22} will enter only through
the outer flux. For the interior calculation take the truncation
order \(T>2a+2N+4\) in~\eqref{eq:4}. Write \(H_{i,d}\) for the
normal metric terms at \(x_i\). The scale \(\delta_i\) below
combines their size with the cutoff error. Its index now labels
solutions, whereas the divisors in \eqref{eq:19} were indexed
by degree. Put
\[
 \delta_i=\lambda^D+\sum_{d=2}^{D-1}\lambda^d |H_{i,d}|+R^{-a},
 \qquad K_i(y)=\sum_{d=2}^T \lambda^d H_{i,d}(y).
\]
Here \(|\cdot|\) is any fixed coefficient norm. Pass to limits
\begin{equation}\label{eq:23}
 \lambda^D/\delta_i\to b,\quad R^{-a}/\delta_i\to \tau,\qquad
 \sum_{d=2}^D\lambda^d H_{i,d}/\delta_i\to K_\infty
\end{equation}
coefficientwise. The uniform bound on the degree \(D\) coefficients
ensures that these limits exist along a subsequence.

\begin{proposition}[Local flux identities]\label{prop:flux}
In the notation of \eqref{eq:23} one has
\begin{equation}\label{eq:24}
 \mathcal D(K_\infty)\le0,\qquad
 \mathcal B(K_\infty,\partial_j K_\infty)=0\quad(1\le j\le n),
\end{equation}
with strict inequality if \(\tau>0\). \end{proposition}
Indeed if \(\tau>0\), the stop must be a contact after passage to a subsequence since
\(\lambda^{\gamma a}=o(\lambda^D)\).

The normalization in~\eqref{eq:23} allows the outer cutoff error to be of
the same size in energy as the inner correction. We will need strong
convergence only for the metric terms. For compactly cut off metric coefficients use the norm
\[
 \|K\|_*^2=\sum_{j=0}^N\int U^2(1+|y|)^{2j-2N}|\partial^j K|^2\,dy.
\]
Use cutoffs fixed in \(y/R\), supported inside the contact ball and equal to one on a
smaller concentric ball. A degree \(d\) term costs at most
\begin{equation}\label{eq:25}
 C\lambda^d |H_{i,d}|
 (1+\textstyle\int_1^R r^{2d-2a-1}\,dr)^{1/2}.
\end{equation}
This follows by dyadic summation, also for a dilation or a translation derivative and
with differentiated cutoffs. Consequently the cut off \(K_i/\delta_i\) converge strongly
in this norm to \(K_\infty\), and likewise for those derivatives.

For \(D<d<a\) use \(\lambda^d=o(\lambda^D)\), for \(d=a\) the extra square root of a
logarithm is harmless, and for \(d>a\) use \((\lambda R)^d R^{-a}=o(R^{-a})\). The
weighted suprema of the unnormalized coefficients with derivatives through \(2N+2\),
weighted by \((1+|y|)^j\), are \(O((\lambda R)^2)=o(1)\).

\emph{Metric variation estimates.}
We record the operator bounds that will also be used for the
localized perturbations in Section~\ref{sec:9}. For determinant-one variations \(P(K)=P_{\exp K}\) the bilinear form of \(P(K)-P(0)\) is
\(O(\epsilon)\) on \(E\times E\) when these suprema are bounded by small \(\epsilon\).
The linear source on \(U\) has dual norm \(O(\|K\|_*)\), the nonlinear metric remainder
on \(U\) costs \(O(\epsilon\|K\|_*)\), and the cubic metric remainder paired with two
bubbles costs \(O(\epsilon\|K\|_*^2)\). The polarized versions hold with one of the
metric factors replaced by a differentiated one as above.

To see this, naturality and constant scaling give smooth coefficient contractions of
total differential order \(2N\) counting the scalar arguments and metric derivatives.
Integrate by parts from any factor with more than \(N\) derivatives until each has at
most \(N\), differentiating smooth coefficients by the chain rule. If one factor has
more than \(N\) derivatives, all the others
together have fewer than \(N\). A single integration by parts
therefore reduces the excess. Bound undifferentiated smooth coefficients uniformly. Use
\(U(1+|y|)^{-j}\) for bubble derivatives, the indicated supremum for surplus metric
factors, and Cauchy--Schwarz on the two remaining factors, assigning one metric factor
to each bubble in a mixed norm. For a free scalar factor use the iterated Hardy bound
\(\|(1+|y|)^{j-N}\partial^j w\|_2\le C\|w\|_E\), valid by \(2N<n\). This proves the
estimates, also with cutoffs. On bounded charts the same calculation with smooth volume
density applies. It proves the continuity used in~\eqref{eq:5}--\eqref{eq:6}.

Replacing the actual scaled metric by \(\exp K_i\) in the equation incurs an error on
annuli \(r\asymp1+|y|\) at most \(C(\lambda r)^{T+1}r^{-2N-2a}\), including the unit
ball with \(r=1\). Its cutoff dual norm is \(O((\lambda R)^{T+1}R^{-a})\) by the Sobolev
inequality and dyadic summation. Tested against \(ZV\) or \(\partial_jV\) its integral
is \(O((\lambda R)^{T+1}R^{-2a})\). In particular there is no volume-form error at the
retained orders.

\begin{lemma}[Scalar error]\label{lem:error}
Let \(w=\chi_R(V-U)\) for a cutoff supported within \(R/2\), one through \(R/3\). Then,
after passage to a subsequence,
\begin{equation}\label{eq:26}
 \|w\|_E=O(\delta_i),\qquad w/\delta_i\rightharpoonup w_\infty,\qquad
 \mathcal L w_\infty=-F_{K_\infty}.
\end{equation}
\end{lemma}
\begin{proof}
Commute the cutoff through the equation. Every annular commutator is
\(O(R^{-2N-2a})\) pointwise, hence \(O(R^{-a})\) in \(E^*\). The linearized nonlinear
remainder is \(o(1)\|w\|_E\) there and in the interior in dual norm. The coefficient
after division by \(V-U\) tends locally to zero and is bounded by \(C U^{p-1}\in
L^{n/(2N)}\). The metric estimates now give
\(\|\mathcal L w\|_{E^*}\le C\delta_i+o(1)\|w\|_E\).

If the asserted bound failed, normalization by \(\|w\|_E\) and the inverse off \(K\)
would give strong convergence to a unit Jacobi field. On compact sets the normalized
equation gives \(C^1\) convergence by interior estimates. Its principal coefficients
converge smoothly, its zeroth order coefficient is bounded, and the forcing from the
metric applied to \(U\) is \(O(\delta_i/\|w\|_E)\) locally with derivatives. The value
and gradient at zero vanish, excluding every nonzero field in \(K\). This proves the
bound.

Testing on fixed compact sets gives the last equation of \eqref{eq:26} because the
cutoff terms escape. Weak convergence suffices because the metric factors converge
strongly.
\end{proof}

\subsection{The two evaluations of the localized flux}

\begin{proof}[Proof of Proposition~\ref{prop:flux}]
We evaluate one localized integral in two ways. The equation
expresses it as the corrected metric Hessian. Moving the flat
operator across the cutoff expresses it in terms of the regular
part in Lemma~\ref{lem:contact}.

Let \(X\) denote \(Z=y\cdot\partial+a\) or \(\partial_j\), and let \(X_0\) denote its
vector field part. Use a fixed smooth cutoff \(\chi(y/R)\) equal to one near zero,
supported in \(|y|<R/4\). Set \(P_0=(-\Delta)^N\). The local integral is
\[
 I_X=\int \chi (XV)(P_0 V-cV^p).
\]
Here \(\chi\) denotes the scaled cutoff. We first compute this integral by the metric
error. Extend \(V\) by \(U+w\), and cut \(K_i\) off outside the region used, with the
extension equal to the given data on the support of \(\chi\). For \(A=P(K_i)-P_0\),
self-adjointness and \(X^*=-X-2N\epsilon_X\), \(\epsilon_Z=1,\epsilon_{\partial_j}=0\),
give
\[
 -2\int\chi(XV)AV
 =\int V\{\chi([X,A]+2N\epsilon_X A)+(X_0\chi) A-[A,\chi]X\}V.
\]
For \(d_\lambda(y)=\lambda y\), naturality and constant scaling give
\[
 P(K_i\circ d_\lambda)(V\circ d_\lambda)
   =\lambda^{2N}(P(K_i)V)\circ d_\lambda .
\]
Differentiating at \(\lambda=1\) gives the commutator for \(Z\),
and translation covariance gives the other one. Thus the bracket
with the order correction is \(DP(K_i)[X_0 K_i]\), by translation and scaling of the
operator. The terms with derivatives of \(\chi\) are \(o(R^{-2a})\) by the annular
bounds, with at least one small metric factor. In the first term one may replace
\(\chi\) by one at the same cost, since the extension of the metric is compactly
supported at scale \(R\) and \(U+w\) has the same annular bounds. The error from
\eqref{eq:4} has already been estimated.

The linear metric variation on two \(U\)'s is zero by criticality. To spell out the
remaining terms, write \(G_i=X_0K_i\) for the extended polynomial derivative. After
multiplying by \(1/2\), the surviving integral is
\[
 \tfrac12\langle U,D^2P(0)[K_i,G_i]U\rangle
 +\langle w,DP(0)[G_i]U\rangle+o(\delta_i^2).
\]
Indeed the term with two \(w\)'s costs \(o(1)\|w\|_E^2\). The remainder with one \(w\)
costs \(o(1)O(\delta_i)\|w\|_E\), and the pure-bubble remainder costs
\(o(1)O(\delta_i^2)\). In the mixed term the divided source converges in the dual norm
by \eqref{eq:25}, so it pairs with the weak limit in~\eqref{eq:26}. Taylor expansion
with \eqref{eq:25}--\eqref{eq:26} therefore gives
\begin{equation}\label{eq:27}
 \begin{aligned}
 \lim I_X/\delta_i^2
 &=J_{gg}(K_\infty,X_0 K_\infty)+J_{gw}(X_0K_\infty,w_\infty)\\
 &=-\tfrac a2 C_{N,n}\mathcal B(K_\infty,X_0K_\infty).
\end{aligned}
\end{equation}
This argument includes the scalar gauge correction even when the limiting polynomial has
scalar-type terms.

For the second evaluation, the full flat boundary expression, in integrated cutoff form, is
\begin{equation}\label{eq:28}
 2 I_X=\int V\{[P_0,\chi]X-(X_0\chi)P_0\}V
       +\frac{2c}{p+1}\int(X_0\chi)V^{p+1}.
\end{equation}
Indeed \([X,P_0]=-2N\epsilon_X P_0\), and \(a(p+1)=n\). Equivalently
\[
 [P_0,\chi]=\sum_{j=0}^{N-1}(-\Delta)^j(-\Delta\chi-2\nabla\chi\cdot\nabla)(-\Delta)^{N-1-j}.
\]
Thus all normal orders are retained. In \eqref{eq:28} the apparent order \(2N\) can be
integrated once by parts on the annulus. Alternatively interior regularity
in~\eqref{eq:22} there gives convergence also through order \(2N\). Translation costs
\(O(R^{-2a-1})\). For dilation multiply by \(R^{2a}\). The nonlinear term is
\(O(R^{-2N})\) and the limit is the flat quadratic flux of \(F\) in~\eqref{eq:22}, i.e.
one half of the commutator integral in~\eqref{eq:28} at unit scale.

In this paragraph use the quadratic identity \eqref{eq:28} with \(c=0\), and write
\(I_X^{\mathrm{lin}}\) for its left-hand integral before doubling.
To evaluate it, the cutoff can be shrunk within the punctured ball without changing the
flux, by applying \eqref{eq:28} to a difference of cutoffs. The regular part alone gives
zero, and the singular part alone gives zero by scaling (a constant flux proportional to
the radius raised to the power \(-2a\)). In the mixed part replacing \(H\) by \(H(0)\) costs \(O(r)\)
at cutoff radius \(r\) by the derivative counts in~\eqref{eq:28}.

For the remaining mixed part, smooth the fundamental solution inside the region where the
cutoff is one, leaving its outer values unchanged. In the quadratic integral \(I_Z^{\mathrm{lin}}\) the constant
contributes \(a H(0)\int P_0(2^a|z|^{-2a})=a H(0)2^a/c_*\), with that integral
understood via the smoothing. The flux in~\eqref{eq:28} is unchanged on its support. We
obtain
\[
 \lim I_Z/\delta_i^2=\tau^2 a\,2^a H(0)/c_* .
\]
For a translation the same normalization gives
\(O((R^{-a}/\delta_i)^2/R)=o(1)\). The negative factor in
\eqref{eq:27} therefore gives both assertions of \eqref{eq:24}.
When \(\tau>0\), first contact gives \(H(0)>0\) and the dilation
inequality is strict. The cutoff commutator accounts for all
normal derivatives without imposing boundary data.
\end{proof}

\section{Accumulation on one smooth metric}\label{sec:8}

\begin{proof}[Upper bounds and sufficiency in Theorem~\ref{thm:main}]
First we use dilation alone. Positivity through degree \(D-1\)
forces the degree \(D\) scale to control the normalization, even
when the actual coefficient of that degree is small.
The quantities in~\eqref{eq:23} satisfy
\[
 b+\tau+\sum_{d=2}^{D-1}|(K_\infty)_d|=1,
 \qquad (K_\infty)_D=b\lim_i H_{i,D},
\]
where the last limit can be taken after passage to a subsequence.
If \(b=0\) in~\eqref{eq:23}, the top degree disappears. By positivity through \(D-1\),
\eqref{eq:24} forces \(K_\infty=0\) and \(\tau=0\). This contradicts the definition of
\(\delta_i\). Thus, uniformly by subsequences,
\begin{equation}\label{eq:29}
 \lambda^d |H_{i,d}|=O(\lambda^D)\quad(2\le d<D),\qquad R^{-a}=O(\lambda^D).
\end{equation}
For the Weyl derivative of order \(d-2\), metric dilation
contributes the factor \(\lambda^{-d}\) in returning to the original
norm. Thus \eqref{eq:4} gives \eqref{eq:1}, since the products of two or more scaled
coefficients are \(O(\lambda^{2D})\) and a conformal change only adds lower jets with
bounded factors. We may henceforth use \(\lambda^D\) as the denominator in~\eqref{eq:23}
and \eqref{eq:24}.

We next use the fact that the coefficients at different centers
are Taylor coefficients of one smooth metric. Suppose \(x_i\to x_*\)
and the limiting degree \(D\) coefficient is nonzero. For now allow
either sign of \(\sigma\). All Weyl derivatives
below order \(\ell\) vanish at \(x_*\). In a limiting
orthonormal frame denote the leading Weyl polynomial by
\[
 T(y)=\frac1{\ell!}\nabla^\ell W(x_*)[y,\ldots,y].
\]
The derivatives are symmetric in the differentiated slots by lower vanishing. The top
linear Weyl polynomial is \(T\), by \eqref{eq:4} and \eqref{eq:29}.

\emph{Displacement large compared with the bubble scale.}
If \(\operatorname{dist}(x_i,x_*)/\lambda\to\infty\), take a limiting direction of the
displacements. Taylor's formula for \(\nabla^{\ell-1}W\), which is \(O(\lambda)\) at
\(x_i\), gives contraction of \(\nabla^\ell W(x_*)\) with this direction equal to zero.
Indeed the Taylor remainder after the linear term is
\(o(d_g(x_i,x_*))\), so division by the displacement eliminates
both the remainder and the \(O(\lambda)\) value at \(x_i\).
Equivalently, the top coefficient is admissible along this axis.
The same division gives no symmetry for the lower rescaled
coefficients. This is why they were free in Section~\ref{sec:5}.

\emph{Bounded displacement in bubble units.}
Otherwise pass to a subsequence with displacement divided by \(\lambda\) tending to
\(u_*\) in normal coordinates at \(x_*\). The full limiting polynomial satisfies
\[
 W'[K_\infty](y)=T(y+u_*).
\]
Indeed the scaled Weyl tensor in the chart, divided by \(\lambda^D\), is the original
Weyl tensor times \(\lambda^{2-D}\) in the moving frames, with smoothly varying factors
tending to the identity. The coordinate argument is \(x_*+\lambda(u_*+y+o(1))\) in those
frames. The scaled metric expansion gives the left side by \eqref{eq:29}. Since \(W'\)
has constant coefficients of order two,
\[
 W'[(E_0+u_*\cdot\partial-D)K_\infty]=0.
\]
The commutator used here is
\(W'[E_0 K]=(E_0+2)W'[K]\). Hence the argument of \(W'\)
in the last display is a gauge variation by Lemma~\ref{lem:normal}
and the degree-zero and degree-one cases. Pairing with \(K_\infty\)
and using the translation identities in \eqref{eq:24} now gives
\[
 0\ge\mathcal D(K_\infty)
 =D\mathcal B(K_\infty,K_\infty)
   -\sum_j (u_*)_j \mathcal B(K_\infty,\partial_j K_\infty)
 =D\mathcal B(K_\infty,K_\infty)>0 .
\]
This contradiction excludes bounded displacement. It is here that
translation stationarity is essential.

Thus for either sign, survival at order \(\ell\) requires a
unit vector \(e\) with \(\nabla^\ell W(x_*)[e,\cdot,\ldots,\cdot]=0\).
For \(\sigma<0\) the last test of Proposition~\ref{prop:sign}
now contradicts \eqref{eq:24}. The top coefficient must vanish,
and positivity on the lower degrees forces the whole limit to
vanish. This gives the little-oh estimates.

To pass from critical points to the entire superlevel set, center
the inner limit argument at any \(z_i\) with \(u_i(z_i)\ge\kappa m_i\),
scaling by \(2u_i(z_i)^{-1/a}\). The same Green representation gives
a bubble, now possibly translated and dilated. Multiplying back
by the chart's conformal multiplier, which tends to one in
\(C^2_{\rm loc}\) after rescaling, gives the same limit for the
original solutions. Its strict maximum gives an interior local
maximum of those solutions in a fixed scaled ball for all large
\(i\), with height at least half the value at the origin.
The corresponding critical points are within
\(O(\mu_i)\) of \(z_i\) and have height at least \(\kappa m_i/2\).
Taylor expansion along the joining geodesic transfers the estimates
through order \(\ell\), with remainder \(O(\mu_i^{\ell+1-b})\) at
order \(b\). The subsequence argument gives uniformity.

If \(Z_{L-1}(g)=\varnothing\), an unbounded sequence would contradict continuity at a
limiting maximum. The same implication holds for smaller \(j\) by inclusion.
An upper bound on \(m\) gives subsequential convergence at least
in \(C^{2N-1}\) by interior estimates on the closed manifold. The equation and bounded
inverse give \(m\le C m^p\), excluding convergence to zero. Every nonzero nonnegative
limit is strictly positive by the kernel, and one bootstraps to smooth convergence.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{thm:critical}]
For \(g\in\mathcal N(o)\) the preceding argument gives lower
vanishing and the directional condition, the latter automatic for
\(T_o=0\). With denominator \(\lambda^D\) the limiting polynomial
in \eqref{eq:24} has top coefficient \(A\), so
\(\mathfrak d(A)\le\mathcal D(K_\infty)\le0\). These conditions
persist under \(C^D\) limits, using compactness of the unit sphere
and the continuous inverse of \(W'\) on \(J_D\).

If \(\mathfrak d(A)=0\), every such limit \(K_\infty\) is the
unique minimizing lift of its top coefficient. It is even, since
reflection through the origin fixes the top degree and preserves
the form. Thus all odd degrees in \eqref{eq:29} are little-oh.
By \eqref{eq:4} the same holds in \eqref{eq:1} for odd \(b\),
as lower derivatives in a conformal change gain a power of \(\lambda\).
For \(\sigma>0\) this precludes \eqref{eq:3} already at \(b=1\).

For \(\sigma<0\), Proposition~\ref{prop:sign} forces \(A=0\),
equivalently \(o\in Z_\ell(g)\). Sufficiency for this sign follows
from Theorem~\ref{thm:closure} with \(s=L=\ell+1\) and \(r=D\).
\end{proof}

The directional condition above can rule out a point even when
\(\sigma>0\) and all derivatives below order \(L=\ell\) vanish
there. Indeed, for any fixed unit \(e\) the map
\[
 J_D\longrightarrow W'[J_{D-1}],\qquad H\longmapsto\partial_e W'[H]
\]
is onto. Integrate a representative in the \(e\)-direction and
normalize by Lemma~\ref{lem:normal}. The rank is at least \(n\),
since multiplying a nonzero member of \(J_2\) by arbitrary
homogeneous polynomials of degree \(D-3\) gives that many independent
elements of \(J_{D-1}\). The union of these kernels over the unit
sphere has measure zero by the constant rank and dimension count.
In a flat chart of a conformally round metric take a generic
\(H\in J_D\) multiplied by a radial cutoff equal to one near the
origin and a small nonzero constant as metric logarithm.
This gives an excluded jet while preserving the operator hypotheses.
Thus vanishing below \(s=\ell\) no longer suffices for approximation
by \(\mathcal R_s(o)\) in \(C^{s+2}\).

\begin{proof}[Proof of Corollary~\ref{cor:analytic}]
First work at critical points of comparable height converging to
a point where \(g\) is analytic in a neighborhood. In this proof
\(q_i\) measures the size of the entire rescaled jet through
degree \(D\). Put
\[
 q_i=\sum_{d=2}^D\lambda^{d-D}|H_{i,d}|.
\]
We have \(q_i\to0\) by the little-oh proof. If the claimed rate for
\(q_i\) fails, pass to a subsequence with \(q_i/\lambda^\nu\to\infty\).
Repeat Section~\ref{sec:7} with the cap on the contact radius and
the denominator in \eqref{eq:23} replaced respectively by
\[
 R_*=\lambda^{-1}(\lambda^{a-D}/q_i)^{1/(2a)},\qquad
 \delta_i=\lambda^D q_i+R^{-a}.
\]
In \eqref{eq:23} retain only the limits defining \(\tau\) and
\(K_\infty\). The coefficient ratios are bounded by construction,
whereas \(\lambda^D/\delta_i\) need no longer be bounded.
For the stopping argument, \(R_*\to\infty\), \(\lambda R_*\to0\) and
\(R_*^{-a}=o(\lambda^D q_i)\). In \eqref{eq:25} a degree
\(D<d<a\) now costs \(O(\lambda^{D+1})=o(\lambda^D q_i)\).
The case \(d=a>D\) can occur only for \(d\ge D+2\) by the
negative entries of the tables, so the logarithm is harmless.
For \(d>a\) the cost is still \(o(R^{-a})\). These are the only
changes needed for \eqref{eq:24}, including its strict sign when
\(\tau>0\), since then the stop is a contact.

Now \(\sum_{d=2}^D |(K_\infty)_d|+\tau=1\). Positivity on
lower degrees and \eqref{eq:24} imply \((K_\infty)_D\ne0\).
By Proposition~\ref{prop:sign} it has no admissible axis.
Thus, passing to limiting frames, \eqref{eq:4} gives
\[
 |\nabla^{\ell-1}W(x_i)|=O(\lambda q_i),\qquad
 q_i^{-1}\nabla^\ell W(x_i)\longrightarrow A_*,
\]
where \(A_*\) is a nonzero multiple of
\(\partial^\ell W'[(K_\infty)_D]\) and contraction in one
derivative slot is injective as a map on vectors. Here
\(\delta_i/(\lambda^D q_i)\to(1-\tau)^{-1}<\infty\) because
the top term survives.

In a fixed analytic chart choose \(n\) components \(F\) of
\(\nabla^{\ell-1}W\) giving an invertible minor of this contraction.
Then \(|F(x_i)|=O(\lambda q_i)\) and
\(\|DF(x_i)^{-1}\|=O(1/q_i)\), since the connection terms are
\(O(\lambda q_i)\). On a ball of radius \(C\lambda\) about \(x_i\),
the map \(x\mapsto x-DF(x_i)^{-1}F(x)\) has Lipschitz constant
\(O(C\lambda/q_i)=o(1)\) by the bounded second derivatives of \(F\).
For large fixed \(C\) it maps the ball into itself and gives a
simple zero there. At the limit \(DF=0\) by vanishing through
order \(\ell\). The simple zeros therefore include infinitely many
distinct isolated points tending to this limit. Each is a connected
component of the analytic zero set, contradicting local finiteness
\cite[Corollary~2.7(2)]{BiM}.

Hence \(q_i=O(\lambda^\nu)\), giving the assertion at the critical
points by \eqref{eq:4}. The same Taylor argument as for
Theorem~\ref{thm:main} applies on the superlevel sets since
\(\nu\le1\). All their limiting points as \(m\to\infty\) lie in
\(Z_\ell(g)\). For the local conformal version extend the chosen
positive multiplier smoothly to \(M\). Heights remain comparable
and the superlevel condition holds with a smaller fixed \(\kappa\).
The estimates just proved near the limiting point transfer back
by conformal covariance, which adds only bounded multiples of
lower derivatives.
\end{proof}

\section{Simultaneous realization on a single metric}\label{sec:9}

We now reverse the argument. Given a strictly negative minimum,
can we choose lower coefficients so that the dilation and all
\(n\) translation equations vanish at prescribed centers and
scales? The negative value leaves room to vary the quadratic
terms. We use this freedom to construct a single metric for
the whole sequence, proving the realization assertions of
Theorems~\ref{thm:main}, \ref{thm:closure} and \ref{thm:critical}
together. Necessity in Theorem~\ref{thm:closure} follows by
continuity of the Weyl derivatives through order \(r-2\) when
\(r\ge2\), even for \(C^r\) convergence.

For Theorem~\ref{thm:critical} it remains to treat \(\sigma>0\),
so \(s=L=\ell\). For the closure assertion it suffices to treat
strict negativity in \eqref{eq:jets}. Indeed, for the prescribed axis,
Proposition~\ref{prop:sign} supplies an admissible \(A_-\) with
\(\mathfrak d(A_-)<0\). If \(\mathfrak d(A)=0\), the average of
\(\mathfrak d(A\pm t A_-)\) is \(t^2\mathfrak d(A_-)<0\) for
\(t>0\). Either change is realized by perturbing the normal metric
logarithm by the indicated term with a fixed cutoff, with no
change of lower jets and arbitrarily small smooth cost. This
includes \(A=0\). Such a perturbation changes the prescribed
jet. We treat exact preservation at equality separately at the
end of the proof.

\subsection{Dilation and all translations}\label{sec:faces}

Use \(x=(t,y)\) with \(t\) along the chosen axis. Two degrees
enter the construction. The term of degree \(d=s+2\) at \(o\)
prescribes the first nonzero Weyl derivative. The term of degree
\(D\) at a moving center determines the sign in the reduced
equations. When \(d=D\) we use the same axially independent polynomial
for both purposes. When \(d>D\) the term at \(o\) is of
lower order on the bubble scale, and the unrestricted negative
direction is available. Accordingly choose the trace-free term
\(T_D\) at the centers as follows.
\begin{itemize}
\item For Theorem~\ref{thm:critical} with strict negativity,
take a representative of \(A\) independent of \(t\), as in
Section~\ref{sec:5}, removing its trace.
\item For Theorem~\ref{thm:closure} with \(s=\ell\), take
\(|y|^{D-2}Q\) for a fixed nonzero transverse Weyl quadratic \(Q\).
Here \(\sigma>0\).
\item For \(s>\ell\), take \(|x|^{D-2}Q\) with the same choice
of quadratic.
\end{itemize}
In the last two cases one can take \(Q=\Phi(W)\) with sectional
entries \(+1\) on \(12,34\), \(-1\) on \(13,24\) and zero elsewhere
in four transverse coordinates, diagonal on two-forms.
In all cases \(\mathfrak d\) on the normal representative is
strictly negative, by choice, \eqref{eq:16} or the unrestricted
negative pivot, respectively. Gauge terms do not change the
dilation or translation pairings since their derivatives and
Euler derivatives are again gauge. Thus we have an even polynomial
\(E\) with top \(T_D\), lower terms in the \(J_j\) and
\(\mathcal D(E)<0\). Indeed the minimizing odd part vanishes
by parity and lower positivity. Strict negativity permits small
perturbations making every even degree \(4,\ldots,D-2\) nonzero.

More explicitly, for a prescribed last coordinate \(t_0\) in each angular block, take
the lower vector \(-A^{-1}b\,t_0\) for the partition
\(\left(\begin{smallmatrix}A&b\\b^t&c_0\end{smallmatrix}\right)\) of the dilation
matrix. The lower block is positive definite, and strict negativity of the sum of the
resulting Schur costs is open under the indicated perturbation.

We reserve one quadratic direction for dilation and pair each
of \(n\) further quadratic directions with a cubic. This makes the
translation equations diagonal without imposing a symmetry on
the background.
Fix a nonzero diagonal Weyl quadratic \(Q_0\). For each coordinate
\(j\), including \(t\), choose a diagonal Weyl quadratic \(Q_j\)
on the other \(n-1\) coordinates. Here diagonal refers to the
underlying tensor on two-forms. Require the \(Q_j\), \(1\le j\le n\),
to be orthonormal for \(\mathcal B\), orthogonal to \(Q_0\), and
to satisfy
\[
 \mathcal B(E,\partial_l(x_jQ_j))+
 \mathcal B(x_jQ_j,\partial_l E)=0\qquad(1\le l\le n).
\]
These are at most \(2n\) homogeneous linear conditions at each
successive choice before normalization. The available dimension
is \((n-1)(n-4)/2>2n\). Indeed the sectional entries satisfy the
\(n-1\) independent zero row sums, since a relation would give
\(a_i+a_l=0\) for all distinct indices in the block.
Each \(x_jQ_j\) belongs to \(J_3\), and \(\partial_j Q_j=0\).

Write \(q\) for the free quadratic coefficient used for dilation
and \(\mathbf r\) for the translation parameters. Set
\[
 O=\epsilon\sum_{j=1}^n x_jQ_j,\qquad
 H(q,\mathbf r)=E+O+qQ_0+\sum_{j=1}^n r_jQ_j .
\]
Then \(\mathcal B(H,\partial_l H)=\epsilon r_l\).
Indeed only even--odd pairings contribute. Derivatives of
quadratics are gauge. The terms involving \(E\) cancel by the
imposed conditions. Under coordinate reflections each diagonal
quadratic is invariant, whereas \(\partial_l(x_jQ_j)\) transforms
by the product of signs at \(j,l\). Thus for \(j\ne l\) its
pairing with any of the chosen quadratics vanishes. For \(j=l\)
it equals \(Q_l\), giving the assertion by orthonormality.

Choose \(\epsilon>0\) small enough that \(\mathcal D(E+O)<0\).
At \(\mathbf r=0\) the dilation form is a quadratic in \(q\),
negative at zero with positive leading coefficient. Of its two
simple roots choose one at which the quadratic metric term is
nonzero. At most one value of \(q\) can cancel that term since
\(Q_0\ne0\). Take a short closed interval about that root,
then small symmetric intervals about zero for each \(r_j\), keeping
that component nonzero. On the resulting
box each equation has opposite strict signs on its two faces.
If \(D>4\), now add to \(O\) small nonzero multiples of
\(t^l Q_t\) for every odd \(3\le l\le D-3\), where \(Q_t\) denotes
the quadratic assigned to the \(t\)-direction. These terms are
in \(J_{l+2}\) and preserve the face signs by compactness. Thus
every homogeneous degree \(2,\ldots,D\) is nonzero modulo gauge
throughout the box. At degree three the terms \(x_jQ_j\) have
distinct reflection characters.

\subsection{Local replacement and the Green function}\label{sec:flat}

To implant the profiles we need an exact model near \(o\).
The replacement will be small in the prescribed jet topology,
but its higher derivatives can be large. We check invertibility
and positivity of the Green kernel directly at the replacement
scale.

For Theorem~\ref{thm:closure} fix \(g\in\mathcal G\) with
\(o\in Z_{r-2}(g)\). After the smooth conformal change and choice
of coordinates in Section~\ref{sec:2}, write
\(g_0=\delta+O(|x|^{r+1})\) at \(o=0\), with differentiated Taylor
bounds. For \(r=1\) ordinary normal coordinates suffice.
For Theorem~\ref{thm:critical} with strict negativity set \(r=D\).
In this case arrange
\(g_0=\exp T_D+O(|x|^{D+1})\). Indeed after normalizing through
degree \(D\), a coordinate change and conformal factor of the
orders in Lemma~\ref{lem:normal} replace \(A\) by \(T_D\)
and leave the lower degrees unchanged.

On \(B_\rho\) replace \(g_0\) by its indicated model, Euclidean
in the first case and \(\exp T_D\) in the second. Interpolate by
a fixed cutoff at scale \(\rho\) to \(g_0\) outside \(B_{2\rho}\).
Denote the result by \(g_\rho\). The change costs
\(O(\rho^{1-\alpha})\) in \(C^{r,\alpha}\). We claim that
\(g_\rho\in\mathcal G\) for small \(\rho\), although its higher
derivatives need not be uniformly bounded.

Write \(A_g\) for \(P_g\) with the volume density included, acting
into the dual space. By the derivative count of Section~\ref{sec:7},
the difference of the forms for \(A_{g_\rho}\) and \(A_{g_0}\)
is bounded in absolute value on \(u,w\) by
\[
 C\rho^{r+1}\sum_{i,j=0}^N \rho^{i+j-2N}
       \int_{B_{2\rho}}|\partial^i u|\,|\partial^j w|\,dx .
\]
Indeed in coordinates scaled by \(\rho\) the metric change is
\(O(\rho^{r+1})\) in each fixed smooth norm. Integrate by parts
to leave at most \(N\) derivatives on either function, then scale
back. The local \(L^2\) norm of \(\partial^i u\) is at most
\(C\rho^{N-i}\|u\|_{H^N}\) by Sobolev and H\"older. Invertibility
therefore persists by the inverse bound \(H^{-N}\to H^N\).

Let \(d_0\) denote distance for \(g_0\), and \(G_\rho,G_0\) the
two kernels. For fixed \(\rho\) the quantity
\(M_\rho=\sup_{x\ne y} d_0(x,y)^h |G_\rho(x,y)|\) is finite by
the parametrix. For \(z\in B_{2\rho}\), interior estimates at a
small multiple of \(\min(\rho,d_0(z,y))\) give
\[
 |\partial_z^j G_\rho(z,y)|\le
 C M_\rho\,d_0(z,y)^{-h}\min(\rho,d_0(z,y))^{-j}
 \qquad (j\le N)
\]
with \(C\) independent of \(\rho\), by the scaled metric bounds.
Apply the inverse difference identity
\(A_{g_\rho}^{-1}-A_{g_0}^{-1}
 = A_{g_0}^{-1}(A_{g_0}-A_{g_\rho})A_{g_\rho}^{-1}\).
The form estimate on the two kernels gives
\[
 |G_\rho(x,y)-G_0(x,y)|\le C\rho^{r+1} M_\rho\,d_0(x,y)^{-h}.
\]
To see the integral bound put \(u=d_0(x,z),\ w=d_0(z,y)\).
After expanding \(\min(\rho,w)^{-j}\le w^{-j}+\rho^{-j}\)
it suffices to integrate
\(\rho^{i+j-2N}u^{-h-i}w^{-h-j}\) over \(B_{2\rho}\).
For \(i+j<2N\), on \(u\le w\) take out
\(C d_0(x,y)^{-h}\) and integrate \(u^{-h-i-j}\), at cost
\(O(\rho^{2N-i-j})\). Interchange \(u,w\) on the other half.
For \(i=j=N\) split at half the separation about each pole and
use dyadic annuli outside both balls. The inner integrals cost
\(O(d_0(x,y)^{-h})\) since \(h+N<n\), and the annular costs
decay with exponent \(2(h+N)-n=h>0\).
These integrable bounds also justify the kernel identity off the
diagonal, by testing first against smooth sources with disjoint
supports and using local integrability of the kernel derivatives
through order \(N\).

Absorption now bounds \(M_\rho\) uniformly. Since
\(\inf_{x\ne y} d_0(x,y)^h G_0(x,y)>0\), the claim follows.
Fix such a \(\rho\). We will undo the original smooth conformal
change at the end.

\subsection{The metric family}

In \(B_\rho\) use the fixed logarithm \(\theta T_d^{\rm fix}\)
near zero, where
\[
 T_d^{\rm fix}(y)=
 \begin{cases}
 T_D & s=\ell,\\
 y_1^s Q & s>\ell .
 \end{cases}
\]
For the strict case of Theorem~\ref{thm:critical},
\(r=D=s+2\) and this logarithm is already
present and we take \(\theta=1\). In the Euclidean model cut it
off smoothly inside the ball and choose \(\theta>0\) small.
In both cases it is independent of \(t\), is trace-free and has
nonzero linear Weyl tensor, by the choice of \(T_D\) or the fact
that \(y_1^s Q\) is a nonzero member of \(J_d\).

Put \(x_i=(1/i,0)\), \(\rho_i=1/(100 i^2)\), \(\lambda_i=e^{-i^2}\), and take
\(\eta_i=1\) for \(s=\ell\), \(\eta_i=e^{-i}\) for \(s>\ell\).
The fixed term is independent of the axial coordinate, so
translation to \(x_i\) introduces no lower powers. For \(s=\ell\)
it already supplies the entire top term of the profile, which
must therefore be subtracted from the local addition. Let \(q_i\)
now denote the free coefficient of \(Q_0\) at the \(i\)-th center.
For any sequence of parameters \((q_i,\mathbf r_i)\) in the box
add to the logarithm
\begin{equation}\label{eq:30}
 \theta\sum_{i\ge i_0}
 \chi((x-x_i)/\rho_i)\,\eta_i\lambda_i^D\,
 [H(q_i,\mathbf r_i)-\mathbf1_{\{s=\ell\}}T_D]((x-x_i)/\lambda_i)
\end{equation}
with a smooth radial cutoff equal to one on the unit ball, zero beyond radius two. The
supports are disjoint and inside the region of the fixed logarithm
for large \(i_0\). Exponentiate the resulting matrix there.

The sum of localized additions in~\eqref{eq:30} is smooth and flat at zero. Indeed a
term of degree \(j\) has derivative of order \(k\) bounded by
\(C_k\eta_i\lambda_i^{D-j}\rho_i^{j-k}\). The degree \(D\) localized term occurs only
with \(\eta_i=e^{-i}\). These bounds are uniform on the product of
the boxes and give continuity into \(C^\infty\) for the product
topology. The resulting family has trace-free logarithm near
the centers. In the critical case the entire degree \(D\) jet
at zero and all lower jets of \(g_0\) have been preserved.

The condition \(\nabla^s W\ne0\) everywhere has to hold after
we restore the original conformal representative. We arrange it
away from the centers while leaving a ball about \(o\) untouched,
so that the exact local model survives for every parameter.
Let \(f\) be the original fixed conformal multiplier, so
\(g_0=f^{2/a}g\). For a perturbed metric \(g'\) impose the
condition on \(\widetilde g=f^{-2/a}g'\). At zero the first
nonzero Weyl derivative has order \(s\), by the fixed logarithm,
flatness of the additions and conformal covariance. First use
only the fixed logarithm. Protect a small ball where
\(\nabla^s W_{\widetilde g}\ne0\), leaving a collar with the same
property. Outside this ball an arbitrarily small smooth perturbation
of \(g'\), independent of the parameters, achieves nonvanishing of
that derivative on the compact exterior of the collar.

Indeed at each point variations with only the degree \(s+2\) jet
nonzero through that order have image of dimension at least
\(\dim J_{s+2}>n\) in the derivative, by the principal part
\(\partial^s W'\), Lemma~\ref{lem:normal} and the nonzero
conformal factor. For the dimension bound multiply \(Q_0\) by all
homogeneous polynomials of degree \(s\ge2\). Use cutoffs and
select more than \(n\) independent components in a local frame.
The rank persists on a neighborhood. Take finitely many such
neighborhoods and use all their perturbations as parameters.
In each neighborhood the common zero set of the chosen components
in point and parameter space has codimension greater than \(n\).
Its projection has measure zero by Sard's theorem. Small parameters
outside the finite union suffice, keeping the collar nonvanishing.

Take \(i_0\) large so that the additions in \eqref{eq:30} are
supported inside the protected ball and small in \(C^{s+2}\).
All perturbations after local replacement can be kept in any prescribed
smooth neighborhood of \(g_\rho\) by the same choices, using the
finitely many seminorms defining a smaller neighborhood. Thus
\(g'\in\mathcal G\) uniformly, and \(\widetilde g\) is as close
to \(g\) in \(C^{r,\alpha}\) as desired. In the solution argument
we write \(g\) for the metric \(g'\) before restoring the factor.

Inside the protected ball we can now read off the logarithm
at the bubble scale. Write
\(b_i=\theta\eta_i\lambda_i^D,\ R_i=\rho_i/\lambda_i\).
On \(|z|<R_i\), the
logarithm in \(x=x_i+\lambda_i z\) is exactly
\begin{equation}\label{eq:31}
 K_i(z)=b_i H(q_i,\mathbf r_i)(z)
       +\mathbf1_{\{s>\ell\}}\theta\lambda_i^{d}T_d^{\rm fix}(z).
\end{equation}
We have \(R_i^{-a}=o(b_i)\). After a fixed cutoff of \(K_i\)
in \(z/R_i\) equal to one near zero,
\(K_i/b_i-H(q_i,\mathbf r_i)\to0\) in the metric norm of
Section~\ref{sec:7}, also after a dilation or translation
derivative (the polynomial on the right is uncut).

For the extra term use \eqref{eq:25} with \(d=s+2>D\).
If \(d<a\) the quotient costs \(O(\lambda_i^{d-D}/\eta_i)\),
if equal add a factor \(\sqrt{\log R_i}\), and if greater it
costs \(O(\rho_i^d R_i^{-a}/(\eta_i\lambda_i^D))\). The weighted
suprema of the unnormalized metric deviations tend to zero.
These statements are uniform in every parameter and remain true
if the scales decrease faster than specified. In the closest case
\(h=2D+1,\ d=D+1\), the squared relative cost is
\(O(\rho_i\lambda_i/\eta_i^2)\). Thus the possible failure of
integrability at the higher degree does not affect the leading form.

\subsection{Solving the projected equation}

Work on \(M\) with the family just constructed. Let \(B_i,Z_{i,j}\) be
rescalings by \(\lambda_i^{-a}\) of \(U\) and of \(ZU,\partial_j U\), cut off smoothly
using for every test and the bubble the same fixed nonnegative radial profile
\(\xi((x-x_i)/\rho_i)\) with \(\xi=1\) on \(B_{1/4}\) and support in \(B_{1/2}\)
within~\eqref{eq:31}.

Take all \(n+1\) cutoff Jacobi fields as tests. Their Gram
matrix for the bilinear form of \(P_g\) converges uniformly to
their positive definite flat Gram matrix by cutoff convergence
and the form bounds. Write \(Y_i\subset H^N(M)\) for their
orthogonal complement with respect to this form. This gives a
uniformly bounded splitting even if the form is indefinite on
\(H^N(M)\).

\begin{lemma}[Uniform inverse]\label{lem:inverse}
The bilinear form
\[
 L_i=P_g-pc B_i^{p-1}
\]
on \(Y_i\) has a uniformly bounded inverse onto \(Y_i^*\). \end{lemma}
\begin{proof}
First, \(L_i Z_{i,j}=o(1)\) in \(H^{-N}\) for these modes, by \eqref{eq:31}, cutoff
convergence and the Euclidean Jacobi equation. In fact the norm is \(O(b_i+R_i^{-a})\)
by the linear source estimate with the Jacobi field in place of \(U\), since it and its
derivatives obey the same bounds as \(U\).

To prove the inverse claim take hypothetical unit approximate null
vectors \(v_i\) in \(Y_i\). By testing the missing modes and using
the bounded splitting, \(L_i v_i\to0\) in \(H^{-N}\). On rescaling
about \(x_i\) the vectors have
a subsequence weakly converging in the local energy sense to an element of \(E\),
strongly in local \(L^2\). Indeed first cut off in a fixed coordinate ball and use the
uniform Sobolev bound, then dilate. The limit is a Jacobi field
orthogonal to all modes by the Gram limit, approximating each mode
first by a compactly supported one. Thus the limit is zero.

The potential integral \(\int B_i^{p-1}v_i^2\,dv_g\) tends to zero
by local convergence and the arbitrarily small \(L^{n/(2N)}\)
tail of \(U^{p-1}\). By Cauchy--Schwarz in this weighted integral
and the uniform Sobolev bound, \(B_i^{p-1}v_i\to0\) in \(H^{-N}\).
Hence \(P_g v_i\to0\) there, contradicting uniform invertibility
of \(P_g\) on the compact family. Self-adjointness and the lower
bound give surjectivity. This proof works along any sequence of
parameters.
\end{proof}

We solve for \(w_i\in Y_i\) by contraction.
The residual \(J_w(g,B_i)\) has \(H^{-N}\) norm \(O(b_i)\).
In scaled coordinates its leading term is \(b_i F_H\), where
\(H=H(q_i,\mathbf r_i)\). The linear approximation follows from
\eqref{eq:31} and the strong metric norm convergence there. Higher
metric terms cost \(o(b_i)\) by Section~\ref{sec:7}. Cutoff errors on a
scaled annulus of radius comparable with \(R_i\) have dual norm \(O(R_i^{-a})\) by the
same derivative counting as in~\eqref{eq:26}. These estimates transfer to
closed-manifold dual norms by testing functions cut off in a fixed coordinate ball and
using critical scaling.

Thus the equation \(J_w(g,B_i+w_i)|_{Y_i}=0\) has a unique small solution in \(Y_i\)
with \(\|w_i\|_{H^N}=O(b_i)\). Indeed the nonlinear remainder has Lipschitz bound
tending to zero on shrinking balls uniformly in \(i\), by H\"older's inequality with
exponent \(p+1=2n/(n-2N)\) and continuity of \(s\mapsto(s_+)^{p-1}\) from bounded
\(L^{p+1}\) sets to \(L^{(p+1)/(p-1)}\) with modulus \(C(t+t^{\min(p-1,1)})\). Writing
\(\mathcal N_i(w)=J_w(g,B_i+w)-J_w(g,B_i)-L_i w\),
the equation is
\[
 w_i=-\big(L_i|_{Y_i}\big)^{-1}
 \left(\big[J_w(g,B_i)+\mathcal N_i(w_i)\big]\big|_{Y_i}\right).
\]
Here the restriction inside the inverse means the restricted bilinear
form. The Lipschitz estimate gives a contraction on the ball of radius
twice the inverse bound times the dual norm of the initial residual.
A zero initial residual allows \(w_i=0\).

For each fixed \(i\) the result depends continuously on the whole product of parameters.
This follows from smooth metric convergence, the explicit Gram
projections and continuity of inversion. More explicitly, extend
the restricted bilinear form to the fixed space by the identity
matrix on the mode coefficients, with zero cross terms, and
extend the right hand side by zero on the modes.

\subsection{The remaining equations}

\begin{lemma}[Reduced residuals]\label{lem:residual}
Let \(X=Z\) or any \(\partial_j\) in the scaled coordinates, with cutoff Jacobi test \(Z_{i,X}\).
Uniformly on the product,
\begin{equation}\label{eq:32}
 b_i^{-2} J_w(g,B_i+w_i)[Z_{i,X}]
 =\frac a2 C_{N,n}\mathcal B(H,X_0H)+o(1).
\end{equation}
Here \(H=H(q_i,\mathbf r_i)\). \end{lemma}
\begin{proof}
The coefficient of the pairing in \eqref{eq:32} has the opposite
sign to that in \eqref{eq:27}. In the flux the generator acts
on the solution, while here we test the residual of the perturbed
bubble. To recover the same pairing for a prescribed top term
that need not be TT, we must keep the first scalar correction.
Pass along any subsequence to a limiting
profile, also denoted by \(H\). Write \(\phi=XU\).
The linear contribution of \(w_i\) is \(O(b_i^2)\) by the bound
on \(L_i Z_{i,X}\). For the nonlinear remainder use
\(|Z_{i,X}|\le C B_i\) with the same cutoff and, for \(s\ge0\),
\[
 s |(s+t)_+^p-s^p-p s^{p-1}t|
 \le C(s^{p-1}|t|^2+|t|^{p+1})
\]
by splitting at \(|t|=s/2\). This gives \(O(b_i^2)\) also for \(p<2\).

For the pure bubble residual extend the scaled metric logarithm by a radial cutoff equal to one on \(B_{1/2}\) and supported in \(B_{3/4}\) in units of \(R_i\) and use the full flat bubble and Jacobi field. The
error is \(O(R_i^{-2a})\), since all terms on the annulus have the decay of two bubbles
and total derivative order \(2N\), or decay as \(U^{p+1}\), and the exterior flat
residual is zero.

Write \(U_\tau(z)=e^{a\tau}U(e^\tau z)\) for dilation and
\(U_\tau(z)=U(z+\tau e_j)\) for translation in direction \(j\). In either case a
change of variables in the action gives
\[
 \left.\frac{d}{d\tau}J(\exp K,U_\tau)\right|_{\tau=0}
   =-J_K(\exp K,U)[X_0K],
\]
where \(J_K\) denotes differentiation in the logarithmic metric
coordinate. At \(K=0\) the metric derivative vanishes.
Expand by \eqref{eq:31} and the polarized bounds in Section~\ref{sec:7}.
The pure bubble contribution divided by \(b_i^2\) therefore tends
to \(-J_{gg}(H,X_0H)\).

In particular the full residual is \(O(b_i^2)\) in \(H^{-N}\),
since it vanishes on \(Y_i\) and the splitting is bounded.
Rescale \(w_i/b_i\) in the bubble chart, with a cutoff in a fixed
coordinate neighborhood as in Lemma~\ref{lem:inverse}. It converges
along a subsequence weakly in \(E\) and strongly in local \(L^2\)
to a solution \(w_H\) of \(\mathcal L w_H=-F_H\).
Indeed divide the equation by \(b_i\) and test on fixed scaled
balls. The initial residual gives \(F_H\), the scalar linearization
converges on compact tests, and \(\|\mathcal N_i(w_i)\|_{H^{-N}}=o(b_i)\).

In this scaling \(L_iZ_{i,X}/b_i\) converges in the dual norm to
\(DP_\delta[H]\phi\), by the linear source estimate with \(\phi\)
in place of \(U\), since \(R_i^{-a}=o(b_i)\). The linear and
nonlinear contributions of \(w_i\), divided by \(b_i^2\), thus
have sum tending to
\[
 \langle DP_\delta[H]\phi,w_H\rangle
 -\frac{cp(p-1)}2\int U^{p-2}\phi\,w_H^2 .
\]
For the nonlinear limit, the preceding pointwise bound gives
an \(L^1\) term of size \(O(b_i^{p-1})\) and a constant times
\(U^{p-1}\) times the square of the rescaled correction.
The latter is uniformly integrable on compact sets by strong
\(L^2\) convergence, with uniformly small tails by H\"older.
After passage to pointwise convergence almost everywhere, Taylor
expansion at \(U>0\) and uniform integrability give the limit.

This sum equals \(-\langle F_{X_0H},w_H\rangle\). Indeed
differentiating covariance as in Section~\ref{sec:7} gives
\[
 F_{X_0H}+DP_\delta[H]\phi=(X+2N\epsilon_X)F_H .
\]
Pair the right side with \(w_H\) and use \(X^*=-X-2N\epsilon_X\).
The result is
\[
 \langle \mathcal L w_H,Xw_H\rangle
 =\frac{cp(p-1)}2\int U^{p-2}\phi\,w_H^2 ,
\]
by invariance of the flat kinetic energy and integration by parts
in the potential, using \(a(p-1)=2N\).
To justify the pairing, first cut off \(H\) at large radius and choose
the energy solution orthogonal to \(K\). For these inputs the
solution divided by \(U\) is smooth on the sphere by elliptic
regularity, so the differentiations are valid. The cutoffs converge
in the metric norm together with their \(X_0\)-derivatives. The
solutions converge in \(E\) by the inverse bound, and all terms
in the identity for the sum are continuous in these norms since
\(|\phi|\le C U\). Any fixed kernel component can be added
throughout. Combining the sum with the pure bubble term gives
\eqref{eq:32} by \eqref{eq:5}--\eqref{eq:6}. The subsequence
argument proves uniformity.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:main}, \ref{thm:closure} and~\ref{thm:critical}]
Choose \(i_0\) sufficiently large for the face signs of Section~\ref{sec:faces} to
persist simultaneously in~\eqref{eq:32}. The estimates are uniform
also when \(i_0\) increases. Indeed, allowing each earlier localized
addition to be absent enlarges its parameter space by one isolated
point and still gives a compact family by the same tail estimates.
At every retained index \eqref{eq:31} is unchanged.
For any finite initial set of indices, fix the remaining
parameters arbitrarily. The Poincar\'e--Miranda theorem applied to the finite product of
boxes gives simultaneous zeros for the selected indices, since for each coordinate
the two opposite face signs are uniform in every other coordinate. Compactness of the
countable product and continuity for each index give a common parameter sequence
annihilating every residual.

Freeze this metric. For each index the residual vanishes on the
whole space by the direct sum decomposition. Thus \(u_i=B_i+w_i\)
solves \(P_g u_i=c(u_i)_+^p\).

\emph{Positivity and regularity.}
We show that the weak solutions are smooth and strictly positive. For fixed \(i\) write
the equation with potential \(c(u_i)_+^{p-1}\in L^{n/(2N)}\). Split this into a bounded
function and a part of arbitrarily small critical norm. The operator \(P_g^{-1}\) times
the small part is a contraction on \(L^r\) for any two prescribed finite exponents
\(r\ge p+1\), by the Sobolev mapping \(L^s\to L^r,\ 1/s=1/r+2N/n\). The bounded part
gains integrability by this same mapping. Successively inverting by the common Neumann
series at old and new exponents gives all finite \(r\), taking steps smaller than
\(2N/n\) in reciprocal exponents. Elliptic regularity gives continuity. The positive
inverse kernel and the nonzero bubble norm give strict positivity, hence smoothness.

\emph{Volume.}
In the normalization of Section~\ref{sec:2} the round volume is
\(V_c=\int_{\mathbb R^n}U^{p+1}\).
The norm bound on \(w_i\) gives weak concentration at zero with
this mass. For the strict inequality use the projected equation
tested on \(w_i\). Taylor expansion, with the uniform modulus of
the scalar Hessian used in the contraction, gives
\[
 J(g,B_i+w_i)=J(g,B_i)+\tfrac12 J_w(g,B_i)[w_i]+o(b_i^2).
\]
The second term divided by \(b_i^2\) tends along the subsequence
of Lemma~\ref{lem:residual} to \(\tfrac12\langle F_H,w_H\rangle\)
by strong convergence of the divided initial source and weak
convergence of the correction. In \(J(g,B_i)\) replacing the cutoff
bubble by \(U\) with the extended logarithm costs \(O(R_i^{-2a})\).
The linear metric variation vanishes. Thus the two quadratic
terms combine by \eqref{eq:5}--\eqref{eq:6} to give, uniformly,
\[
 \left(\frac12-\frac1{p+1}\right)c
 \left(\int_M u_i^{p+1}\,dv_g-V_c\right)
 =-\frac a4 C_{N,n} b_i^2\mathcal B(H,H)+o(b_i^2).
\]
Here we used the equation to evaluate the action at both solutions.
The form is uniformly positive on the compact set of profiles, so
the strict inequality holds after dropping finitely many indices.

\emph{Location of all global maxima.}
We have \(\|u_i-B_i\|_{p+1}\to0\) and the bubble norm tends to a positive constant. In
particular the scaled maximum \(M_i=\lambda_i^a\max u_i\) is bounded below by a positive
constant from the mass on a fixed scaled ball.

At any maximum of height \(m_i\), rescale by \(m_i^{-1/a}\). The new function is bounded
by one with value one, so uniform interior estimates give a fixed positive \(L^{p+1}\)
mass on a ball of that scale. If \(M_i\to\infty\), the cutoff bubble has vanishing mass
on every such ball by its bound \(C\lambda_i^{-a}\). This contradicts norm convergence.
Likewise a maximum escaping all fixed scaled balls about \(x_i\) contradicts the bubble
tail estimate.

Thus the functions rescaled by \(\lambda_i\) are uniformly bounded. They converge on
compact sets in \(C^2\) to \(U\) by regularity and norm convergence.
Its unique maximum is at zero. Therefore \emph{every} global maximum
is \(x_i+o(\lambda_i)\) and \(M_i\to2^a\). Strict concavity on a
small fixed scaled ball gives uniqueness and nondegeneracy for large \(i\).

\emph{Transfer of the jets.}
On these compact sets the scaled metric logarithm divided by \(b_i\) is
\(H(q_i,\mathbf r_i)+o(1)\) smoothly by \eqref{eq:31}. Thus for \(0\le j\le\ell\) the rescaled
\(j\)-th Weyl derivative divided by \(b_i\) at any maximum equals \(\partial^j
W'[H_{j+2}](0)+o(1)\), where \(H_{j+2}\) denotes the degree \(j+2\) component of that
profile. Its norm is uniformly bounded below by compactness of the box,
nonvanishing of the component modulo gauge and Lemma~\ref{lem:normal}. Undoing the scale
multiplies the norm by \(\lambda_i^{-j-2}\). The derivative of order \(s\)
stays nonzero by continuity at zero. For \(s=L\) this proves
\eqref{eq:3} and sharpness of \eqref{eq:2}, since \(Z_j\subset Z_L\)
for \(j\ge L\). The sphere is available by Section~\ref{sec:2}.

For \(s>\ell\) and any prescribed positive modulus tending to
zero, choose the scales still smaller so its supremum on
\((0,i\lambda_i]\) is at most \(e^{-2i}\). All estimates used
in~\eqref{eq:30}--\eqref{eq:32} persist.

\emph{Restoring the conformal factor.}
For any fixed smooth positive \(F\), replace \(g\) by \(F^{2/a}g\)
and \(u_i\) by \(u_i/F\). Invertibility, kernel positivity, the
volume measures and common-zero conditions are preserved. The
smooth divisor is bounded above and below and tends on the inner
scale in \(C^2\) to \(F(0)\). The same mass and concavity arguments
give a unique nondegenerate maximum at \(x_i+o(\lambda_i)\) with
\(\mu_i\asymp\lambda_i\). In computing any derivative up to \(\ell\)
the lower jets introduced by the conformal change cost an extra
factor of at least \(\lambda_i\) relative to \eqref{eq:3}, while
the derivative of order \(s\) at zero changes by a nonzero factor.

Take \(F=f^{-1}\) for the approximating metrics. The exterior
perturbation was chosen for precisely this representative.
Undoing the fixed coordinate and conformal changes preserves
the agreement through degree \(D\) in the strict case. This
proves sufficiency in Theorem~\ref{thm:critical} since
\(\mathcal R_L(o)\subset\mathcal N(o)\).
In Theorem~\ref{thm:closure} the agreement through order \(r\)
follows in the same coordinates since the fixed term has degree
\(s+2>r\) and the localized additions are flat at zero.
For the separate assertion about constant positive \(Q_{2N}\)-curvature
take \(F\) equal
to one of the constructed solutions. This preserves \(Z_s=\varnothing\)
without requiring closeness or nonvanishing of \(\nabla^s W\)
everywhere in the new representative. Finally undoing the
normalization of \(c\) multiplies the solution volumes and \(V_c\)
by the same constant and has no effect on the conclusions.
\end{proof}

\begin{proof}[Preserving the critical jet at equality in Theorem~\ref{thm:critical}]
At equality we seek approximants in \(\mathcal N(o)\) with
the original jet. For \(\sigma>0\) the evenness argument in
Section~\ref{sec:8} already precludes the simultaneous sharp rates
in \(\mathcal R_L(o)\) with that jet. If \(A=0\), use
Theorem~\ref{thm:closure} with \(s=\ell+1\) and \(r=D\).
Suppose \(A\ne0\) and \(\mathfrak d(A)=0\) in
\eqref{eq:jets}, so \(\sigma>0\). Keep a trace-free representative
\(T_D\) independent of \(t\) in the local replacement of
Section~\ref{sec:flat}. Take \(T_-\) of the same kind representing
\(A_-\) above. For each \(i\) choose a sign so that
\[
 T_{D,i}=T_D\pm e^{-i}T_-
\]
has strictly negative minimized form, by the averaging argument.
Only the coefficients at the moving centers will be changed.
Use Section~\ref{sec:faces} separately for each \(T_{D,i}\), obtaining
profiles \(H_i\) on compact boxes. Their coefficients can be kept
uniformly bounded. Indeed the minimizing lower terms depend linearly
on the top, the auxiliary quadratics are normalized, and the roots
in \(q\) are bounded since the positive leading coefficient is fixed.
All small perturbations and box widths may be taken at most one.
In this argument \(\delta_i>0\) denotes the least absolute value
of the leading terms in \eqref{eq:32} on their respective faces.
This margin may tend to zero, so the uniform error estimate used
for one fixed box no longer ensures the required signs. Instead
we will fix \(i\) first and decrease its scale until the error
is smaller than half its own margin.

Take \(s=\ell\), \(\theta=\eta_i=1\) and use \(H_i-T_D\) in
\eqref{eq:30}, subtracting the \emph{original} top term.
The localized degree \(D\) change is now \(O(e^{-i})\) in
coefficients. The smoothness, flatness and compactness estimates
therefore persist uniformly for \(0<\lambda_i\le e^{-i^2}\).
For compactness of the metric family alone we can include zero
scales by continuing each coefficient \(\lambda_i^{D-j}\)
to zero, retaining the degree \(D\) term.

For each fixed \(i\) let \(\lambda_i\downarrow0\). In the cutoff
of the bubble and tests and in the local estimates use the radius
\(\widehat\rho_i=\min(\rho_i,\lambda_i^\beta)\) with
\(0<\beta<1-D/a\), leaving the metric cutoff unchanged.
Then \(R_i=\widehat\rho_i/\lambda_i\) satisfies
\(R_i^{-a}=o(\lambda_i^D)\), and on the scaled ball we have
exactly \(K_i=\lambda_i^D H_i\). The weighted suprema tend to zero
by \(O(\widehat\rho_i^D)\), and cutoff convergence in the metric
norm, also for the differentiated profiles, follows from \(D<a\).
Thus the proofs of Lemmas~\ref{lem:inverse} and~\ref{lem:residual}
apply as \(\lambda_i\downarrow0\), uniformly in all parameters and
all other scales. They use only these local estimates and compactness
of the ambient family in \(\mathcal G\).

Choose each scale small enough that the projected solution exists,
\(\|w_i\|_{H^N}\le 1/i\) and the error in \eqref{eq:32} is less
than \(\delta_i/2\). These choices are independent. The product argument and the
location of the maxima now give a metric in \(\mathcal N(o)\)
after restoring the conformal factor. The localized changes are
flat at \(o\), so the prescribed jet is unchanged.
\end{proof}

\section{Scope of the computation}\label{sec:10}

The computer-assisted part of the proof is the finite sign
comparison in Section~\ref{sec:cones}. The supplement
\code{verify.py} works over the rationals. Its inputs are the
intervals of Section~\ref{sec:1}, the recurrence \eqref{eq:19}
and the angular normalizations. The recurrence, the degree bounds
and the proof for \(h\ge47\) were derived in the text without
interpolation.

\emph{The strip calculation.}
For each fixed \(h\) compute \(\Delta_i R_i\) as in
Section~\ref{sec:quadrant}, storing polynomial coefficients in
ascending order. In the successive lists for \(F_{k,s,j}\) the
first index is always \(k\). The routine \code{cones} forms
these matrices and \eqref{eq:arrow} over \(\mathbb Q[N]\).
For each form and interval specified in Section~\ref{sec:cones},
\code{check\_cone} uses the following test. Write \(D(B)\) for
the diagonal matrix with the same diagonal as \(B\).

\begin{quote}
\small
\begin{verbatim}
Form the interval coefficients B[0], ..., B[last].
For a negative test, write B[0] = [A, b; b^t, c].
    Check the pivots of A and solve A y = -b.
    Set u = (y,1).
For each coefficient B:
    Check symmetry and strict positivity of the diagonal.
    Positive test: check the pivots of 10^7 B - D(B).
    Negative test: require u^t (10^7 B + D(B)) u < 0.
\end{verbatim}
\end{quote}

Checking pivots means successively taking the first scalar pivot
\(a>0\) and replacing the remaining block \(C\) by \(C-bb^t/a\)
for off-diagonal column \(b\). The routines \code{pivots} and
\code{minimizer} perform this elimination and the corresponding
back substitution. The vector is computed once, before changing
the diagonal. For the \(23\) additional comparisons,
\code{higher\_axis} uses the final pivots with their common
factor \(\Lambda_D\) as in Section~\ref{sec:cones}.

\emph{A second evaluation.}
A separate calculation expands the angular-degree-two resolvent
and interpolates the seven cleared moments. It applies the radial
operators before truncation in \code{matrix}. The check
\code{compare\_moments} is a polynomial identity test for
\eqref{eq:21}. Indeed \(v=X,\ N=X^{19}\) sends \(v^i(N^2)^b\)
to distinct powers \(X^{i+38b}\) since \(0\le i\le36\).
On every strip \code{compare\_blocks} compares both matrix
constructions through the largest required degree over
\(\mathbb Q(N)\), giving \(1\,472\) entry identities.
The second calculation checks symmetry, \(1\,245\) pivot signs
on the \(81\) intervals, the sign of \(S_D\) and, when
\(\sigma<0\), the hook and two symmetric inequalities of
\code{other\_types}. Here \code{positive} tests a univariate
polynomial on an interval. The matrix test above uses neither
this routine nor interpolation. The two calculations share the
classification and the angular normalizations.

\emph{The quartic comparison.}
Set \(X=N-3,\ Y=n-2N-47\) and
\((a_1,b_1,c_1)=\Lambda_4(A,B,C)\) for the moments of
\eqref{eq:quartic}. The polynomials
\[
 \begin{aligned}
 P&=((n+4)a_1-3b_1)^2-8a_1c_1,\\
 Q&=9(n+3)(n+6)P-4(n-2)^2 a_1c_1
 \end{aligned}
\]
have nonnegative coefficients in \(X,Y\) and positive constants.
Indeed \(a_1,b_1,c_1\) have total degree at most ten by
Lemma~\ref{lem:moments} and its proof. Thus \(P,Q\) have degree
at most \(22,24\), respectively, and the substitution \(Y=X^{25}\)
in \code{quadrant} keeps all monomials distinct. Positivity of
the constant terms and nonnegativity of the coefficients are
checked by multiplication. Nonnegativity in the binomial basis
also follows from
\(X\binom Xi=i\binom Xi+(i+1)\binom X{i+1}\).

The earlier finite-difference check in \code{tail} samples a
different normalization of \(Q\). Write
\(M^{2,0}=\left(\begin{smallmatrix}a_0&b_0\\b_0&c_0\end{smallmatrix}\right)\)
at degree four, \(e=P_{4,0,0}\) and
\(L_0=(v-1)V_2\Delta_4\). Here \(a_0=2A\), \(e=C/9\) and the
determinant calculation preceding \eqref{eq:quartic} gives
\((n-2)^2(b_0^2-a_0c_0)=((n+4)A-3B)^2-8AC\).
Since \(\Lambda_4=(v-4)_2\Delta_4\) and \(n-2=2(v-1)\), the
sampled polynomial is
\[
 L_0^2\bigl((b_0^2-a_0c_0)(n+3)(n+6)-2a_0e\bigr)
 =\left(\frac{V_2}{6(v-4)_2}\right)^2 Q .
\]
By \eqref{eq:21}, \(V_2\) has degree \(12\) and contains
\((v-4)_2\) as a factor. The quotient on the right has degree
ten before squaring. The total degree in \(X,Y\) is therefore
at most \(2\cdot10+24=44\). Thus the \(49\) samples at
\(Y=0,\ldots,48\) over \(\mathbb Q[X]\) suffice to recover the
polynomial. Forward differences give its coefficients in
\(X^i\binom Yj\), whose nonnegativity gives the check for
nonnegative integral offsets. The integral comparison of
Section~\ref{sec:quadrant} proves the signs independently.

\clearpage
\emph{Normalization checks.}
For all vector and scalar columns through degree eight the program
substitutes \eqref{eq:13} in the projection equations over
\(\mathbb Q(n)\). Over the same field, \code{angular\_controls}
checks the latitude integrals in Section~\ref{sec:5}, and
\code{square\_controls} checks the multipliers in \eqref{eq:arrow}
and the two ratios used to complete squares for \(D=4,6,8\).
At \((N,n)=(3,27)\), \((3,52)\), \((6,34)\), \((11,41)\), \((18,53)\) it compares
all seven moments computed directly from \eqref{eq:7}--\eqref{eq:8}
with both moment calculations. At \((3,52)\) it checks the exact
free pivot, both transverse normalizations and the three remaining
costs. At \((3,27)\) it checks that compressing the radial operator
to the first coordinate before taking powers changes the answer.
The geometric reduction, flux estimates and construction of
solutions are proved in the text.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}